\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\FF}{\mathbb{F}_2}
\newcommand{\Cube}{\{0,1\}^n}
\newcommand{\Fun}{\mathcal{F}_n}
\newcommand{\Pol}[1]{\mathcal{P}_{#1}}
\newcommand{\Nle}[2]{\tbinom{#1}{\le #2}}
\newcommand{\Rk}{\operatorname{rk}}
\newcommand{\Ret}{\operatorname{Ret}}
\newcommand{\NF}{\operatorname{NF}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\Cl}{\operatorname{cl}}
\newcommand{\Var}{\operatorname{var}}
\newcommand{\Red}{\mathsf{R}}
\newcommand{\Wt}{\operatorname{wt}}
\newcommand{\Supp}{\operatorname{supp}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Ex}{\mathbb{E}}
\newcommand{\Bfam}{\mathcal{E}}
\newcommand{\Good}{\mathcal{G}}
\newcommand{\Hyp}{\mathcal{H}}
\newcommand{\Prods}[1]{\mathrm{Prod}_{#1}}
\newcommand{\Core}{\mathcal{T}}
\newcommand{\Lines}{\mathcal{L}}
\newcommand{\Idx}{\mathcal{I}}
\newcommand{\Coef}[2]{\widehat{#1}(#2)}
\newcommand{\Subst}[3]{#1^{[#2\leftarrow #3]}}
\newcommand{\size}[1]{\lVert #1\rVert}
\newcommand{\cc}{\operatorname{cc}}
\newcommand{\pc}{\operatorname{pc}}
\newcommand{\dpt}{\operatorname{dp}}
\newcommand{\prt}{\operatorname{par}}
\newcommand{\SPSP}[1]{\Sigma\Pi\Sigma\Pi^{[#1]}}
\newcommand{\rev}{cada2849423a33ee92582b424f7c9881e5c7292c8cc785e5f742f5f8d61fbb18}

\title{A degree threshold for refuting random CNFs with products of low-degree polynomials}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Refuting random CNFs with products of low-degree polynomials}

\hypersetup{
  pdftitle={A degree threshold for refuting random CNFs with products of low-degree polynomials},
  pdfauthor={Yifeng Li},
  pdfsubject={For every b >= 3 and every density, with high probability over the scopes of a random b-CNF and for every choice of signs, every refutation over the two-element field with binary semantic rules whose lines are linear combinations of products of polynomials of degree at most b-1 uses exponentially many distinct products, while for every unsatisfiable choice of signs products of polynomials of degree b give a refutation with at most as many products as clauses.},
  pdfkeywords={proof complexity, polynomial calculus, semantic proof systems, depth-four algebraic proofs, random CNF formulas, lower bounds, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Alekseev, Gryaznov, Itsykson, Pitassi, Robere and Tzameret introduced semantic polynomial calculus
over $\FF$ whose lines are sums of products of polynomials of degree at most $w$. They showed that
random $3$-CNFs need exponentially many products for $w=1$, and that every unsatisfiable CNF of
width at most $b$ has a short refutation once $w\ge b$. We show that for random $b$-CNFs the
threshold lies exactly at $b$. For every fixed $b\ge3$ and fixed density, with high probability over
the scopes of a random $b$-CNF, every signing that makes the formula unsatisfiable exhibits an
exponential separation between factor degrees $b-1$ and $b$. Every refutation with binary semantic
rules whose lines are $\FF$-linear combinations of products of polynomials of degree at most $b-1$
uses $e^{\Omega(n)}$ distinct products, while at factor degree $b$ a refutation exists with at most
as many nonzero products as there are clauses, with clause axiom lines available free of charge.
Above the first-moment density $\log2/(-\log(1-2^{-b}))$, unsatisfiable signings exist with high
probability. Read for $b=d+1$, this gives on random $(d+1)$-CNFs an exponential separation between every consecutive pair
of bottom degrees $d$ and $d+1$ with $d\ge2$. A quantitative version allows semantic rules with $a$
premises, a linear number of clause axioms as side premises and multipliers of degree linear in
$n/a$, and gives the bound $e^{cn/a^b}/2$ for $a^b\le n$. The proof follows the pseudo-reduction
method of Alekseev et al. The new ingredient is a multiplicative estimate for the rank of the
reduction operator of degree $B$. Counting the sets of $k$ variables that contain no boundary of a
small connected set of clauses, we prove that, for constants $\gamma,\nu,q_0>0$ that depend only on
$b$ and the density, with high probability and for every signing the reduction operator of degree
$B$ over connected sets of at most $\lfloor\gamma n\rfloor$ clauses has rank at least
$\binom nk\exp(-\nu n(4k/n)^b)$ on the functions of degree at most $k$, whenever $1\le k\le B$, $4k\le n$, $n^{-1/2}\le4k/n\le q_0$ and
$\nu n(4k/n)^b\le k/2$, a defect outweighed by the gain of the product approximation at degree at
most $b-1$. The results of this paper are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

Algebraic proof systems over $\FF$ refute an unsatisfiable CNF formula by deriving the constant
$1$ from the polynomials that vanish exactly on the assignments satisfying the clauses
\cite{CleggEdmondsImpagliazzo96,BIKPRS96}. In a semantic system a line may be inferred from at most
two earlier lines whenever it vanishes at every point of $\Cube$ where both premises vanish, and
the strength of the system lies in the class of polynomials allowed as lines
\cite[Section~2.2]{AGIPRT26}. Alekseev, Gryaznov, Itsykson, Pitassi, Robere and Tzameret introduced
semantic $\Sigma\Pi\Sigma$-PC, whose lines are sums of products of affine forms, and semantic
$\SPSP w$-PC, whose lines are sums of products of polynomials of degree at most $w$. They measure a
refutation $\pi$ by the number of distinct nonzero top products occurring in it, which they denote
$S(\pi)$ \cite[p.~4 and Section~2.1]{AGIPRT26}. We write $\operatorname{pr}(\pi)$ for this number,
since $S$ denotes a scope sequence here. Over $\FF$ these systems contain semantic resolution over
parities and semantic resolution over polynomials of degree at most $w$
\cite[Theorems~2.3 and~2.4]{AGIPRT26}, which extend resolution by linear equations
\cite{RazTzameret08apal,ItsyksonSokolov20} and by polynomial equations \cite{Krajicek18,Khaniki22}.
For resolution over parities, lower bounds are known for regular and bounded-depth refutations
\cite{EfremenkoGarlikItsykson25,BhattacharyaChattopadhyayDvorak24,AlekseevItsykson25,EfremenkoItsykson25,BBCI26,ItsyksonPodolskiiShekhovtsov26},
and Braun proved the first superpolynomial lower bound for unrestricted refutations, for the bit
pigeonhole principle \cite{Braun26}. Random CNF formulas are hard for resolution
\cite{ChvatalSzemeredi88,BenSassonWigderson01} and for polynomial calculus over every field
\cite{AlekhnovichRazborov03}, see also \cite{BenSassonImpagliazzo10} for characteristic other
than $2$.

For random CNF formulas Alekseev et al.\ prove two lower bounds. With probability $1-o(1)$ every
semantic $\Sigma\Pi\Sigma$-PC refutation of a random $3$-CNF with $\lfloor\alpha n\rfloor$ clauses
has $\operatorname{pr}(\pi)\ge2^{\Omega_\alpha(n)}$ \cite[Theorem~6.5]{AGIPRT26}. For random CNFs of
width $\lceil\log_2n\rceil$ with $n2^{\lceil\log_2n\rceil}$ clauses, every semantic $\SPSP w$-PC
refutation has $\operatorname{pr}(\pi)\ge\frac14\exp(c_1n/(wc_2^w))$ for absolute constants
$c_1>0$ and $c_2>1$, simultaneously for all $w$ up to a constant multiple of $\log_2n$
\cite[Theorem~7.2]{AGIPRT26}. In the other direction, every unsatisfiable family of polynomials of
degree at most $w$ has a semantic $\SPSP w$-PC refutation whose number of lines is less than twice
the number of polynomials \cite[Proposition~6.15 and Corollary~6.16]{AGIPRT26}. By
\cref{prop:pr}(b), every unsatisfiable system $(C_i^{S,\sigma})_i$ with $S\in\Omega(n,b,m)$ has a
semantic $\SPSP d$-PC refutation $\pi$ with $\operatorname{pr}(\pi)\le2m+1$ once $d\ge b$, and
Alekseev et al.\ note that in this range their systems require different hard instances
\cite[Section~1.3]{AGIPRT26}. For random CNFs of constant width, their paper states an
exponential bound for affine factors on random $3$-CNFs. We prove exponential lower bounds for random
$b$-CNFs, for every $b\ge3$ and every bottom degree up to $b-1$, and hence an exponential
separation between every pair of consecutive bottom degrees $d$ and $d+1$ with $d\ge2$.

\subsection{Main results}

The precise definitions are given in \cref{sec:prelim}. A scope sequence $S=(S_0,\dots,S_{m-1})$
consists of $b$-element subsets of the set $[n]$ of variables, and a sign sequence $\sigma$ fixes
for each scope the values that falsify its clause. The clause axiom $C_i^{S,\sigma}$ is the
indicator of the assignments falsifying the $i$-th clause (\cref{def:cnf}). A finite set $\Core$ of
functions $\Cube\to\FF$, the core, supports a binary scalar refutation with factor degree $d$ if
every member of $\Core$ is a product of functions of degree at most $d$, and some sequence of
functions ending with the constant $1$ consists of clause axioms and of $\FF$-linear combinations
of members of $\Core$, each of which vanishes wherever all members of some set of at most two
earlier lines vanish (\cref{def:refutation}). The size $\size\Core$ is the number of nonzero
members of $\Core$. The scopes of a random scope sequence are $\lfloor\alpha n\rfloor$ independent
uniform $b$-subsets of $[n]$, and a family of events holds with high probability if its probability
tends to $1$ (\cref{def:whp}).

The results below concern the size $\size\Core$. Compared with $\operatorname{pr}(\pi)$, the size
$\size\Core$ identifies products that define the same function and does not charge clause axiom
lines. \Cref{prop:pr} below compares the two measures.

\begin{theorem}[lower bound at factor degree $b-1$]\label{thm:lower}
For every integer $b\ge3$ and every real $\alpha>0$ there is a real $c>0$ such that the following
holds with high probability over $S\in\Omega(n,b,\lfloor\alpha n\rfloor)$. For every sign sequence
$\sigma$ and every finite $\Core\subseteq\Fun$ that supports a binary scalar refutation of
$(C_i^{S,\sigma})_i$ with factor degree $b-1$,
\[
\size\Core\ge e^{cn}.
\]
The statement holds with $c=\mu(\eta/4)^{b-1}/2^{b+5}$, where $\mu$ and $\eta$ are the values given
in \cref{thm:shared}.
\end{theorem}
% Lean: FixedWidthSeparation (B0014/Statements/Main.lean:29), R0045 (B0014/Verify.lean:27), fixedWidthSeparation (B0014/Main.lean:349), thm_lower (P0004/Theorems.lean), thm_lower_explicit, cLower (P0004/Constants.lean)

Factor degree $b-1$ allows every factor of degree at most $b-1$, so the bound holds for every
bottom degree $w\le b-1$ (\cref{lem:degmono}). The statement is uniform over all signings, which
are chosen after the scopes and may depend on them. The random models of \cite{AGIPRT26,Pang26}
draw the signs at random.
% Lean: lower_all_w (P0004/Theorems.lean)

We read a semantic $\SPSP d$-PC refutation of functions $C_0,\dots,C_{m-1}\in\Fun$ in the sense of
\cite[Section~2.2]{AGIPRT26} as a finite nonempty sequence $\pi$ of lines, where a line is a finite
list of formal products $P_1\cdots P_\varsigma$ of polynomials $P_j\in\FF[X_0,\dots,X_{n-1}]$ of
total degree at most $d$. A line defines the function on $\Cube$ that is the sum of the evaluations
of its products. The last line defines the constant $1$, and every line defines some $C_i$ or
vanishes at every point of $\Cube$ at which all lines of some set of at most two earlier lines
vanish.
We write $\operatorname{pr}(\pi)$ for the number of distinct nonzero polynomials $P_1\cdots
P_\varsigma$ obtained by multiplying out the formal products occurring in $\pi$.

\begin{proposition}[the measure of Alekseev et al.]\label{prop:pr}
Let $d\ge0$.
\begin{enumerate}[label=(\alph*)]
\item If $\pi$ is a semantic $\SPSP d$-PC refutation of $C_0,\dots,C_{m-1}\in\Fun$, then some
finite $\Core\subseteq\Fun$ with $\size\Core\le\operatorname{pr}(\pi)+1$ supports a binary scalar
refutation of $(C_i)_i$ with factor degree $d$.
\item If $d\ge b$, $S\in\Omega(n,b,m)$, $\sigma$ is a sign sequence and $(C_i^{S,\sigma})_i$ is
unsatisfiable, then $(C_i^{S,\sigma})_i$ has a semantic $\SPSP d$-PC refutation $\pi$ with
$\operatorname{pr}(\pi)\le2m+1$.
\end{enumerate}
\end{proposition}
% Lean: prop_pr, SemanticSPSPRefutation, lineEval, pr, exists_binaryScalarRefutation_of_semanticSPSP, exists_semanticSPSP_of_unsatisfiable, degree_evalHom_le (P0004/ProofSystems.lean)

\begin{proof}
For (a), let $\Core$ consist of the functions on $\Cube$ defined by the products occurring in
$\pi$, together with the constant $1$. Each of them is a product of functions of degree at most $d$
by \cref{lem:anf}(iii), since a polynomial of total degree at most $d$ is a sum of monomials
$\prod_{i\in A}X_i^{e_i}$ with $|A|\le d$, which define the functions $x_A$. Reading each polynomial
as a function on $\Cube$ turns a line of $\pi$ into an $\FF$-linear combination of members of $\Core$, and the semantic rule is condition (ii) of
\cref{def:refutation} with $|P|\le2$ and $Q=\emptyset$, so $\Core$ supports a binary scalar
refutation with factor degree $d$. Distinct polynomials may define the same function, and zero
polynomials define the zero function, so $\size\Core\le\operatorname{pr}(\pi)+1$. For (b), the
clause axiom $C_i$ is defined by the single product $\prod_{v\in S_i}(X_v+\sigma_i(v)+1)$ of affine
factors. Write each $1+C_i$ as its multilinear polynomial, of total degree at most $b$ by
\cref{prop:depth4} and \cref{lem:anf}(iv). The $m$ axiom lines followed by the lines
$1+\prod_{i\le j}(1+C_i)$ for $j<m$ form a refutation as in the proof of \cref{thm:upper}, and the
products occurring in it are the $m$ axiom products, the $m$ prefix products and the empty
product.
\end{proof}

\begin{corollary}\label{cor:pr}
Let $b\ge3$ and $\alpha>0$, and let $c=\mu(\eta/4)^{b-1}/2^{b+5}$ be the value given in
\cref{thm:lower}. Then $c>0$, and the following holds with high probability over
$S\in\Omega(n,b,\lfloor\alpha n\rfloor)$. For every sign sequence $\sigma$, every $w\le b-1$ and
every semantic $\SPSP w$-PC refutation $\pi$ of $(C_i^{S,\sigma})_i$,
$\operatorname{pr}(\pi)+1\ge e^{cn}$.
\end{corollary}
% Lean: pr_lower (P0004/ProofSystems.lean)

\begin{proof}
Combine \cref{prop:pr}(a), \cref{lem:degmono} and \cref{thm:lower}.
\end{proof}

The upper bound at factor degree $b$ holds for every scope sequence.

\begin{theorem}[upper bound at factor degree $b$]\label{thm:upper}
For all $n,b,m\ge0$, every $S\in\Omega(n,b,m)$ and every sign sequence $\sigma$, if
$(C_i^{S,\sigma})_i$ is unsatisfiable, then some finite $\Core\subseteq\Fun$ supports a binary
scalar refutation of $(C_i^{S,\sigma})_i$ with factor degree $b$ and $\size\Core\le m$.
\end{theorem}
% Lean: WidthFactorsShort (B0014/Statements/Main.lean:68), WidthFactorsShort_holds (B0014/Verify.lean:47), widthFactorsShort (B0014/Completeness.lean:312), thm_upper (P0004/Theorems.lean)

Alekseev et al.\ combine the clause axioms by the lines $1+\prod_{i\in A}(1+C_i)$ along a balanced
binary tree \cite[Proposition~6.15 and Corollary~6.16]{AGIPRT26}. If $(C_i^{S,\sigma})_i$ is
unsatisfiable, then for the balanced binary tree on $[m]$ that splits every interval at its
midpoint, these lines together with the clause axiom lines form a binary scalar refutation with
factor degree $b$ whose core, the products at the non-root internal nodes together with $1$, has
at most $m$ members, so this construction also proves \cref{thm:upper}. The refutation of
\cref{sec:upper} is a convenient implementation along a chain, through the prefix products $\prod_{i\le j}(1+C_i)$, and uses at most
$m$ nonzero products. By \cref{lem:degmono} the same holds for every factor degree $d\ge b$. Together,
\cref{thm:lower,thm:upper} give a dichotomy for random $b$-CNFs. At factor degree $b-1$ every
refutation needs exponentially many products, and at factor degree $b$ every unsatisfiable instance
has a refutation with at most as many products as clauses. The lower bound has content only for
scope sequences that admit an unsatisfiable sign sequence. Above the first-moment density
\[
\alpha_b=\frac{\log2}{-\log\bigl(1-2^{-b}\bigr)}
\]
random $b$-CNFs with random signs are unsatisfiable with high probability, by the argument of Franco
and Paull \cite{FrancoPaull83}.
% Lean: balanced_tree_core, upper_balanced_tree, treeCore (P0004/BalancedTree.lean), upper_all_d, dichotomy_all_signings, unsatisfiable_of_refutes (P0004/Theorems.lean)

\begin{proposition}[unsatisfiability]\label{prop:unsat}
Let $b\ge3$ and $\alpha>\alpha_b$. With high probability over pairs $(S,\sigma)$, where
$S\in\Omega(n,b,\lfloor\alpha n\rfloor)$ is uniform and the sign vectors $\sigma_i\in\Cube$ are
independent and uniform, the system $(C_i^{S,\sigma})_i$ is unsatisfiable.
\end{proposition}
% Lean: RandomUnsatisfiable (B0014/Statements/Main.lean:58), RandomUnsatisfiable_holds (B0014/Verify.lean:37), randomUnsatisfiable (B0014/Completeness.lean:422), prop_unsat (P0004/Theorems.lean)

\begin{corollary}[dichotomy]\label{cor:dichotomy}
Let $b\ge3$ and $\alpha>\alpha_b$. There is a real $c>0$ such that with high probability over
$S\in\Omega(n,b,\lfloor\alpha n\rfloor)$ some sign sequence $\sigma$ makes $(C_i^{S,\sigma})_i$
unsatisfiable, and every such $\sigma$ has the following two properties.
\begin{enumerate}[label=(\alph*)]
\item Some finite $\Core\subseteq\Fun$ with $\size\Core\le\lfloor\alpha n\rfloor$ supports a binary
scalar refutation of $(C_i^{S,\sigma})_i$ with factor degree $b$.
\item Every finite $\Core\subseteq\Fun$ that supports a binary scalar refutation of
$(C_i^{S,\sigma})_i$ with factor degree $b-1$ satisfies $\size\Core\ge e^{cn}$.
\end{enumerate}
\end{corollary}
% Lean: cor_dichotomy, whp_exists (P0004/Theorems.lean)

\paragraph{Consecutive bottom degrees.}
Read for $b=d+1$, \cref{cor:dichotomy} separates every pair of consecutive bottom degrees. Let
$d\ge2$ and $\alpha>\alpha_{d+1}$. With high probability over the scopes of a random $(d+1)$-CNF
with $\lfloor\alpha n\rfloor$ clauses, unsatisfiable signings exist, and for every such signing some
core of size at most $\lfloor\alpha n\rfloor$ supports a binary scalar refutation with factor degree
$d+1$, while every core that supports one with factor degree $d$ has size at least $e^{cn}$. By
\cref{lem:degmono} the upper bound holds for every factor degree at least $d+1$ and the lower bound
for every factor degree at most $d$. Bottom degree $d+1$ is therefore exponentially stronger than
bottom degree $d$ on these formulas.
% Lean: consecutive_degrees (P0004/Theorems.lean)

The binary scalar refutations of \cref{thm:lower} are a special case of a more general format.
Its semantic rules have $a$ premises among the earlier lines and in addition up to $t$ clause
axioms as side premises, and its lines are sums $\sum_{T\in\Core}H_TT$ in which every member $T$
of the core carries a multiplier $H_T$ of degree at most $u$ (\cref{def:refutation}).

\begin{theorem}[lower bound for wide semantic rules]\label{thm:shared}
For every integer $b\ge3$ and every real $\alpha>0$ there are reals $\mu>0$ and $c>0$ such that the
following holds with high probability over $S\in\Omega(n,b,\lfloor\alpha n\rfloor)$. For every sign
sequence $\sigma$, every integer $a\ge2$ with $a^b\le n$, and every finite $\Core\subseteq\Fun$
that supports a shared refutation of $(C_i^{S,\sigma})_i$ with arity $a$, $\lfloor\mu n\rfloor$
side axioms, factor degree $b-1$ and coefficient degree $\lfloor\mu n/a\rfloor$,
\[
\frac{cn}{a^b}\le\log\bigl(2\size\Core\bigr),\qquad\text{equivalently}\qquad
\size\Core\ge\tfrac12e^{cn/a^b}.
\]
Put $M=\max\{1,\alpha\}$, $\chi=b\,(e^{b+1}Mb)^8$, $\gamma=1/(2\chi)$, $\zeta=eMb^2$,
$q_0=(4\zeta)^{-4}$ and $\nu=2(4\zeta)^7+1$. The inequality $cn/a^b\le\log(2\size\Core)$ holds with
$\mu=\gamma/(16b)$ and $c=\mu(\eta/4)^{b-1}/16$, where $\eta=\mu q_0/\bigl(64(\nu+1)8^{b-1}\bigr)$.
\end{theorem}
% Lean: SharedProductsBound (B0014/Statements/Main.lean:48), R0046 (B0014/Verify.lean:32), sharedProductsBound (B0014/Main.lean:304), thm_shared, thm_shared_exp_form (P0004/Theorems.lean), thm_shared_explicit, chiConst, gammaConst, zetaConst, q0Const, nuConst, muConst, etaConst, cShared (P0004/Constants.lean)

The two forms of the conclusion are equivalent because $a\ge2$, $b\ge3$ and $a^b\le n$ give $n\ge8$,
so the left-hand side is positive. For the values of $\mu$ and $c$ given in the theorem, the
hypothesis $a^b\le n$ can be dropped (\cref{prop:arity}). With the core $\{1\}$ the lines are the functions of degree at most
$\lfloor\mu n/a\rfloor$, and \cref{thm:shared} then says that no refutation of this kind exists
when $cn/a^b>\log2$. The constants and the rate
at which the failure probability tends to $0$ depend only on $b$ and $\alpha$. Every unsatisfiable
system also has a binary scalar refutation with factor degree $1$ by a core of at most $2^n$ point
indicators (\cref{prop:complete}). By \cref{lem:degmono,lem:monotone}, the binary scalar and shared
formats with factor degree at least $1$ and arity at least $2$ are therefore complete.
% Lean: thm_shared_exp_form, no_refutation_core_one, coefficientSpan_one, formats_complete (P0004/Theorems.lean), thm_lower_explicit, thm_shared_explicit (P0004/Constants.lean)

\subsection{Relation to earlier work}\label{sec:related}

\paragraph{The method of Alekseev et al.}
The proof follows the method of \cite{AGIPRT26}, which combines the common annihilating polynomial
of Braun \cite{Braun26} with pseudo-reduction operators \cite{Razborov98,AlekhnovichRazborov03}
and Razborov--Smolensky approximation \cite{Razborov87,Smolensky87}. Let $\Pol k$ be the space of
functions of degree at most $k$. Alekseev et al.\ prove that for integers $w\ge1$, $r\ge0$ and
$2w\le k\le n$ with $B=3(k+\max\{d_0,rw\})\le n$, where $d_0$ is the degree of the axioms, every
semantic $\SPSP w$-PC refutation satisfies
\[
\operatorname{pr}(\pi)\ge\frac{\operatorname{rank}(\Red|_{\Pol k})}{2\binom nk}\exp\Bigl(\frac r4
\Bigl(\frac k{2n}\Bigr)^w\Bigr)
\]
\cite[Theorem~4.5 and Corollary~4.6]{AGIPRT26}, where $\Red$ is a linear operator that vanishes on
the axioms and behaves like reduction modulo an ideal up to degree $B$. The rank is at most
$\dim\Pol k=\Nle nk$, which is at most $2\binom nk$ when $3k\le n$, so the bound exceeds $1$ exactly
when the rank exceeds $2\binom nk\exp(-\frac r4(\frac k{2n})^w)$, and since $3rw\le B\le n$ the
exponent $\frac r4(\frac k{2n})^w$ is at most $\frac n{12w}(\frac k{2n})^w$. Their estimates of the rank of the operator
of Mik\v{s}a and Nordstr\"om \cite{MiksaNordstrom24} \cite[Definition~5.2]{AGIPRT26} are additive or apply to narrow clauses.
The lower bound on the rank in Theorem~5.4 of \cite{AGIPRT26} contains the factor
$1-m(k/n)^\xi/(1-4d_{\max}(k/n)^\xi)$, where $\xi$ is a boundary-expansion rate and $d_{\max}$
bounds the degree of the graph of overlapping clauses. When $4d_{\max}(k/n)^\xi<1$, this factor is
positive only if $m(k/n)^\xi<1$, which for $m=\lfloor\alpha n\rfloor$ with $\alpha,\xi>0$ forces
$k/n\to0$. Their Lemma~5.5 bounds the rank for
CNFs with clauses of width two or three in which every variable occurs in at most $d$ clauses below
by $(n-\beta'(k-1))^k/k!$ with $\beta'=1+2d+(2d)^2+(2d)^3$. For $2\le k\le n/(4\beta')$ this bound
lies between $e^{-4\beta'k^2/n}\binom nk$ and $e^{-k^2/(4n)}\binom nk$, so it falls short of
$\binom nk$ by a factor $e^{-\Theta(k^2/n)}$. For affine factors their Theorem~4.4 has the smaller
denominator $2\binom{n-r}k$, and the proof of Theorem~6.5 combines it with Lemma~5.5
\cite[pp.~42--43]{AGIPRT26}. For width $\lceil\log_2n\rceil$ the term $m(k/n)^\xi$ of Theorem~5.4,
with $\xi$ half the width, is $o(1)$ at linear $k$ \cite[p.~51]{AGIPRT26}, and Alekseev et al.\
write that \enquote{to obtain depth-four lower bounds, we must increase the clause width}
\cite[p.~5]{AGIPRT26}. The advance of this paper is an exponential bound through bottom degree $b-1$,
obtained from a multiplicative estimate that keeps the rank fraction positive at linear $k$, with a
defect smaller than the gain.
% Lean: finrank_range_le_two_mul_choose, one_lt_div_mul_exp_iff, div_four_mul_pow_le, lt_one_of_one_sub_div_pos, tendsto_div_zero_of_clauseCount_mul_rpow_lt_one, exp_mul_choose_le_sub_pow_div_factorial (P0004/Estimates.lean)

\paragraph{The new estimate.}
We bound the rank multiplicatively. The operator fixes the monomial $x_A$ of every set $A$ of $k\le B$
variables that contains the boundary of no connected set of at most $s$ clauses. A count over
layers of sets shows that there are at least $\binom nk\exp(-\Wt_{4k/n}(S,s))$ such sets, so the
rank is at least this number when $1\le k\le B$, $4k\le n$ and $\Wt_{4k/n}(S,s)\le k/2$, where
$\Wt_q(S,s)$ is the sum of $q^{|Y|}$ over these boundaries $Y$ (\cref{lem:rank}). The sum of
$(k/n)^{|\partial J|}$ over connected sets $J$ already appears as the union bound in the proof of
their Theorem~5.4 \cite[p.~39]{AGIPRT26}, and the new step is to turn this additive bound into the
multiplicative factor $\exp(-\Wt)$. For random scope sequences, with high probability
$\Wt_q(S,\lfloor\gamma n\rfloor)\le\nu nq^b$ for $n^{-1/2}\le q\le q_0$ (\cref{prop:random}). With high probability and
for every $\sigma$, the rank on $\Pol k$ is therefore at least $\binom nk\exp(-\nu n(4k/n)^b)$ for
$s=\lfloor\gamma n\rfloor$ whenever $1\le k\le B$, $4k\le n$, $n^{-1/2}\le4k/n\le q_0$ and
$\nu n(4k/n)^b\le k/2$, a one-sided bound whose exponent has order $n(k/n)^b$. The gain
$\frac r4(\frac k{2n})^w$ with $r=\lfloor\mu n/a\rfloor$ outweighs it for small constant $k/n$ when
$w\le b-1$, which is how \cref{thm:shared} is proved. At $w=b$ and $s\ge1$ the loss is at least $q^b$ times the
number of distinct scopes, since every scope is the boundary of a single clause, and
\cref{thm:upper} shows that at factor degree $b$ every unsatisfiable sign sequence has a core of at
most $m$ members.
% Lean: rank_random (P0004/Theorems.lean), card_scopes_mul_pow_le_weight (P0004/Estimates.lean)

Both estimates rest on standard tools. The first is a double count over the layers of sets that
avoid a family of sets, a version for sets of fixed size of the lower bound that the
Harris--Kleitman inequality \cite{Harris60,Kleitman66} gives for independent random sets. Balogh,
Morris, Samotij and Warnke prove a hypergeometric version of the FKG inequality for uniformly
random sets of fixed size \cite[Lemma~3.2]{BMSW13}. The second consists of first- and
second-moment bounds on connected sets of clauses following the expansion arguments of
\cite{BenSassonWigderson01,AlekhnovichRazborov03,Alekhnovich11}.

Everything else is taken over from \cite{AGIPRT26}. This includes the system and its measure, the
common annihilator argument in the form of a rank budget \cite[Lemma~4.8]{AGIPRT26}, the product
approximation with its halving step, its explicit bound and the monotonicity of normalised ranks
\cite[Lemmas~4.9 and~4.11 and Claim~4.12]{AGIPRT26}, the reduction operator and the observation that
it fixes monomials over sets that avoid all boundaries
\cite[Definition~5.2, Lemma~5.3 and Section~5.2]{AGIPRT26}, the count of connected clause sets by
spanning trees in the proof of their Theorem~5.4 \cite[p.~39]{AGIPRT26}, and the conjunction
refutation behind \cref{thm:upper}
\cite[Proposition~6.15 and Corollary~6.16]{AGIPRT26}. Pang's Lemmas~4.1 and~4.2
\cite[Section~4]{Pang26} concern normalised ranks and rank decrements in a different quotient
setting. The masking lemma of \cref{sec:reduction} plays the role of their simulation of semantic steps \cite[Lemmas~2.1 and~4.10]{AGIPRT26} and of
the multiplication step in the proof of their Theorem~4.5. The simulation of semantic inferences of
arbitrary arity goes back to Buss, Ko{\l}odziejczyk and Zdanowski
\cite[Lemma~15]{BussKolodziejczykZdanowski15}. What is added here is its quantitative use with
shared products, a separate charge for side axioms and multipliers of bounded degree, as in
\cref{thm:shared}, whereas \cite{AGIPRT26} uses arity $2$ throughout. The contribution of this
paper is the estimate of the rank defect, the resulting threshold between factor degrees $b-1$ and
$b$, with the exponential separation of consecutive bottom degrees, and the quantitative use of
the masking argument in the format of \cref{thm:shared}.

\paragraph{Resolution over polynomials.}
Pang proves exponential lower bounds for the syntactic systems $\mathrm{Res}(\mathrm{PC}_d/
\mathbb{F}_p)$, whose lines are disjunctions of polynomial equations of degree at most $d$ over
$\mathbb{F}_p$, for every prime $p$ and every constant $d$. A random $w_0$-CNF with fixed $w_0\ge3$
and fixed density at least $2^{w_0}$ requires size $\exp(\Omega(n))$ asymptotically almost surely
\cite[Theorem~7.2(a)]{Pang26}, by a degree--size relation \cite[Theorem~1.1]{Pang26} applied to the
degree lower bound of Alekhnovich and Razborov \cite{AlekhnovichRazborov03}. In Pang's argument the
multiplied approximation errors only have to lie in the closure of bounded-degree polynomial
calculus, which the syntactic rules allow \cite[pp.~2--10]{Pang26} \cite[p.~11]{AGIPRT26}. The present
simulation of arbitrary semantic inferences uses exact annihilation of the approximation errors,
which is where the rank defect arises, while Pang's syntactic simulation only requires
bounded-degree derivability of the multiplied error witnesses.

Over $\FF$ a line $\bigvee_j(g_j=c_j)$, with polynomials $g_j$ and constants $c_j\in\FF$, holds
exactly where the product $\prod_j(g_j+c_j)$ vanishes, as in the simulation of
\cite[Theorem~2.4]{AGIPRT26}. We call a finite nonempty sequence $\pi$ of such lines, in which every
$g_j$ has total degree at most $d$, a semantic refutation of $C_0,\dots,C_{m-1}\in\Fun$ in
resolution over polynomials of degree at most $d$ if its last line is the empty disjunction and the
function on $\Cube$ defined by the product of every line is some $C_i$ or vanishes at every point
at which the functions of all lines of some set of at most two earlier lines vanish. We write
$|\pi|$ for the number of lines.

\begin{proposition}[resolution over polynomials]\label{prop:respc}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If $\pi$ is a semantic refutation of $C_0,\dots,C_{m-1}\in\Fun$ in resolution over
polynomials of degree at most $d$, then some finite $\Core\subseteq\Fun$ with $\size\Core\le|\pi|$
supports a binary scalar refutation of $(C_i)_i$ with factor degree $d$.
\item Let $b\ge3$ and $\alpha>0$, and let $c=\mu(\eta/4)^{b-1}/2^{b+5}$ be the value given in
\cref{thm:lower}. Then $c>0$, and the following holds with high probability over
$S\in\Omega(n,b,\lfloor\alpha n\rfloor)$. For every sign sequence $\sigma$, every $d\le b-1$ and
every semantic refutation $\pi$ of $(C_i^{S,\sigma})_i$ in resolution over polynomials of degree at
most $d$, $|\pi|\ge e^{cn}$.
\end{enumerate}
\end{proposition}
% Lean: exists_binaryScalarRefutation_of_semanticResPC, resPC_lower, SemanticResPCRefutation, resLineFun, resLineFun_eq_zero_iff (P0004/ProofSystems.lean)

\begin{proof}
For (a), the functions defined by the products of the lines form a core with at most $|\pi|$
members. Each of them is a product of functions $g_j+c_j$ of degree at most $d$, as in the proof of
\cref{prop:pr}(a), every line is a member of the core, the last line defines $1$, and the
semantic rule is condition (ii) of \cref{def:refutation} with $|P|\le2$ and $Q=\emptyset$. Part (b)
follows from (a), \cref{lem:degmono} and \cref{thm:lower}.
\end{proof}

Pang's theorem covers every prime field and every constant degree $d$, including $d\ge b$.
Alekseev et al.\ announce a companion paper on syntactic systems that extends the bounds for
$\mathrm{Res}(\mathrm{PC}_w)$ to larger degrees \cite[p.~12]{AGIPRT26}, and Conneryd
\cite{Conneryd26} combines Pang's tradeoff with degree lower bounds for random CNFs of logarithmic
width.

\subsection{Limits of the results}\label{sec:limits}

The results hold only over $\FF$. Characteristic $2$ enters the proof in several places. These are
the M\"obius formula for coefficients and the pairings in \cref{lem:anf}(iv) and
\cref{lem:nfsupport}, the identification of $h\cdot\Pol k$ with functions on $\{h=1\}$ in
\cref{lem:rkcount}, the fraction one half in \cref{lem:halfcount}, the identity $(1+\phi)\phi=0$ in
\cref{lem:oneround,lem:iterate}, the identity $F=FF_i+(1+F_i)F$ in \cref{lem:cover}, the
implication from $(T+\Xi)f=0$ to $fT=f\Xi$ in \cref{prop:finite}, and above all the fact that the
indicator $1+g$ of $\{g=0\}$ has the degree of $g$, which \cref{lem:oneround} and \cref{lem:cover}
use. For example, let $p$ be an odd prime and $n\ge1$. Over $\mathbb F_p$ the affine factors
$1-2x_i$ vanish nowhere on $\Cube$, and every zero test $1-(1-2x_i)^{p-1}$ vanishes identically on
$\Cube$, while the product $\prod_i(1-2x_i)=\sum_A(-2)^{|A|}x_A$ is nonconstant and has degree $n$,
the largest $|A|$ with nonzero M\"obius coefficient $\sum_{\tau\subseteq A}(-1)^{|A\setminus\tau|}
f(\mathbf 1_\tau)$. We leave the odd-characteristic threshold open.
% Lean: odd_char_counterexample, coord, signProd, mobiusCoeff, mobiusDegree (P0004/OddCharacteristic.lean)

\Cref{thm:upper} uses lines that are sums of two products, the constant $1$ and a prefix product.
For systems whose lines are single products of polynomials of degree $d\ge b$, such as semantic
resolution over polynomials of degree $d$, the results of this paper say nothing, and Pang's lower
bound \cite[Theorem~7.2(a)]{Pang26} concerns the syntactic systems. The results concern random
formulas only. They give no bound for unrestricted bottom degree, where Alekseev et al.\ prove
superpolynomial lower bounds for other formulas \cite[Theorems~7.12 and~7.14]{AGIPRT26}.

\subsection{The proof}

\paragraph{The finite inequality.}
The proof of \cref{thm:shared} rests on a deterministic inequality (\cref{prop:finite}). Let $S$
be expanding up to $s$ clauses, let $\Red$ be the reduction operator of degree $B$ built from
normal forms modulo the satisfying sets of boundary closures (\cref{sec:reduction}), and suppose
that the conditions of \cref{prop:finite} hold, among them the degree budget
$(a+1)\max(k+b,k+u+rw)+bt\le B$ and $\Wt_{4k/n}(S,s)\le k/2$. If a core $\Core$ of products of
factors of degree at most $w$ supports a shared refutation, then
\[
\frac r4\Bigl(\frac k{2n}\Bigr)^w-\Wt_{4k/n}(S,s)\le\log\bigl(2\size\Core\bigr).
\]
For every member $T$ of the core, \cref{prop:approx} gives a correction $\Xi_T$ of degree at most
$rw$ such that multiplication by $T+\Xi_T$ has rank at most
$2\binom nk\exp(-\frac r4(k/2n)^w)$ on $\Pol k$. A function $f\in\Pol k$ annihilated by every
$T+\Xi_T$ multiplies every line of the refutation to a function of low degree, and the masking
lemma (\cref{lem:mask}) propagates $\Red(fL)=0$ along the refutation, so $\Red(f)=0$. Comparing
ranks (\cref{lem:budget}) bounds the rank of $\Red$ on $\Pol k$ above by $\size\Core$ times the
rank bound of \cref{prop:approx}, and \cref{lem:rank} bounds it below.

\paragraph{The product approximation.}
For a product $T=g_1\cdots g_\varsigma$ of functions of degree at most $w$, each round multiplies the
current approximation by $1+\phi$, where $\phi$ is an $\FF$-combination of the functions $1+g_j$.
At every point where $T$ vanishes, half of these combinations take the value $1$, so some $\phi$
kills half of the rank on degree $k-w$ (\cref{lem:half}). The ratio of the restricted rank to
$\Nle nk$ is non-increasing in the degree, by a local LYM inequality on the down-set of retained
monomials (\cref{lem:ratio}), and each round therefore removes a fraction
$\Nle n{k-w}/(2\Nle nk)$ of the rank on degree $k$ (\cref{lem:oneround}).

\paragraph{Parameters.}
For random scope sequences the proof takes $s=\lfloor\gamma n\rfloor$, $k\approx\eta n/a$,
$r\approx\mu n/a$, $t=\lfloor\mu n\rfloor$ and $w=b-1$. With $q=4k/n$ the gain is of order
$\mu nq^{b-1}/(a8^{b-1})$ and the loss is at most $\nu nq^b$, so one spare power of $q$ pays for the
constant $\nu a8^{b-1}/\mu$. This forces $q$ of order $\eta/a$ and gives the bound $cn/a^b$. The
degree budget is what ties $k$ and $r$ to $n/a$. \Cref{thm:lower} follows from the case $a=2$.

\paragraph{Formal verification.}
The results of this paper are formalised in Lean~4 with Mathlib.
\Cref{thm:lower,thm:upper,thm:shared}, \cref{prop:unsat,prop:complete} and the lemmas behind them form batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0014}{\texttt{B0014}} of the repository
\cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{cada2849}}, where \cref{thm:lower,thm:shared}
are the results \texttt{R0045} and \texttt{R0046}. The Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0004/lean}{\texttt{papers/P0004/lean}} of the
repository of this paper \cite{li2026math} restates these results from the batch and extends them
by the remaining statements of the paper; \cref{app:lean} lists the declarations of each numbered
statement.

\section{Preliminaries}\label{sec:prelim}

Throughout, $n$, $m$ and $b$ are non-negative integers. The variables are the elements of
$[n]=\{0,1,\dots,n-1\}$, and clauses are indexed by $[m]=\{0,\dots,m-1\}$. For a set
$\tau\subseteq[n]$ we write $\mathbf 1_\tau\in\Cube$ for its indicator point. For points
$x,\rho\in\Cube$ and a set $V\subseteq[n]$, the point $\Subst xV\rho$ agrees with $\rho$ on $V$ and
with $x$ outside $V$. Logarithms are natural, and binomial coefficients $\binom pq$ with $q>p$ are
$0$.

\subsection{Functions and degree}

\begin{definition}[functions, monomials and degree]\label{def:functions}
Let $\Fun$ be the $\FF$-vector space of all functions $\Cube\to\FF$, an $\FF$-algebra under
pointwise multiplication. For $A\subseteq[n]$ the \emph{monomial} $x_A\in\Fun$ is the function with
$x_A(x)=1$ if $x_i=1$ for all $i\in A$ and $x_A(x)=0$ otherwise, so that $x_\emptyset=1$. The
\emph{coefficient} of $f\in\Fun$ at $A$ is
\[
\Coef fA=\sum_{\tau\subseteq A}f(\mathbf 1_\tau)\in\FF ,
\]
the \emph{support} of $f$ is $\Supp f=\{A:\Coef fA\neq0\}$, and the \emph{degree} of $f$ is
$\deg f=\max\{|A|:A\in\Supp f\}$, with $\deg 0=0$. For $k\ge0$ let
$\Pol k=\{f\in\Fun:\deg f\le k\}$ and $\Nle nk=\sum_{i=0}^{k}\binom ni$. For $h\in\Fun$ and $k\ge0$
the \emph{restricted rank} of $h$ is
\[
\Rk_k(h)=\dim_{\FF}\bigl(h\cdot\Pol k\bigr),\qquad\text{where } h\cdot\Pol k=\{hf:f\in\Pol k\}.
\]
\end{definition}
% Lean: anfCoeff, degree, pointOf (B0014/Statements/Basic.lean), mono, degLE, binomSum, restrictRank (B0014/Defs.lean)

\begin{lemma}\label{lem:anf}
The following hold for all $f,g\in\Fun$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For all $A,G\subseteq[n]$, $\Coef{x_A}G=1$ if $A=G$ and $\Coef{x_A}G=0$ otherwise.
\item The function $f$ equals $\sum_{A}\Coef fA\,x_A$. The monomials form a basis of $\Fun$, and the
map $f\mapsto\Coef fA$ is linear.
\item The degree satisfies $\deg(f+g)\le\max(\deg f,\deg g)$ and $\deg(fg)\le\deg f+\deg g$. Constants have degree $0$,
and $\deg x_A=|A|$.
\item If $U\subseteq[n]$ and $f(x)=f(y)$ for all points $x,y$ that agree on $U$, then every member
of $\Supp f$ is a subset of $U$, so $\deg f\le|U|$.
\item The space $\Pol k$ is spanned by the monomials $x_A$ with $|A|\le k$, and
$\dim\Pol k=\Nle nk$.
\end{enumerate}
\end{lemma}
% Lean: anfCoeff_mono, eq_sum_anfCoeff, ext_anfCoeff, linearIndependent_mono, degree_add_le, degree_mul_le, degree_const, degree_mono, anfCoeff_add, anfCoeff_smul, anfCoeff_subset_of_depends, degree_le_of_depends, mem_degLE, finrank_degLE (B0014/Anf.lean)

\begin{proof}
For $A,G\subseteq[n]$ the number of sets $\tau$ with $A\subseteq\tau\subseteq G$ is
$2^{|G\setminus A|}$ if $A\subseteq G$ and zero otherwise, and in $\FF$ this number equals $1$
exactly when $A=G$. Since $x_A(\mathbf 1_\tau)=1$ if and only if $A\subseteq\tau$, the coefficient
$\Coef{x_A}G=\sum_{\tau\subseteq G}x_A(\mathbf 1_\tau)$ is this number, which proves (i). For (ii),
every point $x$ has the form $\mathbf 1_{\tau_x}$ with $\tau_x=\{i:x_i=1\}$, and
\[
\sum_A\Coef fA\,x_A(\mathbf 1_{\tau_x})=\sum_{A\subseteq\tau_x}\sum_{\tau\subseteq A}f(\mathbf 1_\tau)
=\sum_{\tau\subseteq\tau_x}f(\mathbf 1_\tau)\sum_{\tau\subseteq A\subseteq\tau_x}1=f(\mathbf 1_{\tau_x}).
\]
If $\sum_Az_Ax_A=0$ with $z_A\in\FF$, then (i) and linearity give $z_G=0$ for all $G$. Hence the
$2^n$ monomials are linearly independent and form a basis, and the coefficients in (ii) are unique.
In (iii) the claims on sums, constants and monomials follow from linearity and (i). For products,
$x_Ax_G=x_{A\cup G}$ gives $fg=\sum_{A,G}\Coef fA\Coef gG\,x_{A\cup G}$, so every member of
$\Supp(fg)$ has the form $A\cup G$ with $A\in\Supp f$ and $G\in\Supp g$ and has at most
$\deg f+\deg g$ elements. For (iv), let $i\in A\setminus U$. The involution
$\tau\mapsto\tau\triangle\{i\}$ of the subsets of $A$ has no fixed points and preserves
$f(\mathbf 1_\tau)$, so the terms of $\Coef fA$ cancel in pairs. Part (v) follows from (ii) and
(iii).
\end{proof}

\begin{definition}[products]\label{def:products}
For $d\ge0$, the set $\Prods d\subseteq\Fun$ consists of all finite products $g_1g_2\cdots g_\varsigma$ with
$\varsigma\ge0$ and $\deg g_j\le d$ for every $j$. The empty product is $1$.
\end{definition}
% Lean: IsProduct (B0014/Statements/Basic.lean)

\subsection{Clause axioms and refutations}

\begin{definition}[scopes, signs and clause axioms]\label{def:cnf}
A \emph{scope} is a $b$-element subset of $[n]$. A \emph{scope sequence} is a sequence
$S=(S_0,\dots,S_{m-1})$ of scopes, and $\Omega(n,b,m)$ is the set of all scope sequences, so that
$|\Omega(n,b,m)|=\binom nb^m$. A \emph{sign sequence} is a sequence
$\sigma=(\sigma_0,\dots,\sigma_{m-1})$ of points of $\Cube$. The \emph{clause axiom}
$C_i=C_i^{S,\sigma}\in\Fun$ is the function with $C_i(x)=1$ if $x_v=\sigma_i(v)$ for all $v\in S_i$
and $C_i(x)=0$ otherwise. The system $(C_i)_{i\in[m]}$ is \emph{unsatisfiable} if for every
$x\in\Cube$ some $C_i(x)$ is nonzero. For $J\subseteq[m]$ put
$\Sat(J)=\{x\in\Cube: C_i(x)=0\text{ for all }i\in J\}$, so that $\Sat(\emptyset)=\Cube$.
\end{definition}
% Lean: Scopes, Signing, clauseAxiom, axioms, Unsatisfiable (B0014/Statements/Basic.lean), Sat (B0014/Defs.lean)

The clause axiom $C_i$ is the indicator of the set of assignments that falsify the clause
$\bigvee_{v\in S_i}(x_v\neq\sigma_i(v))$, and only the restriction of $\sigma_i$ to $S_i$ matters.
A clause axiom vanishes at $x$ if and only if $x$ satisfies its clause, and the system is
unsatisfiable if and only if the CNF formula of its clauses is. By \cref{lem:anf}(iv),
$\deg C_i\le b$ and every member of $\Supp C_i$ is a subset of $S_i$.
% Lean: clause_axiom_semantics, ClauseSat (P0004/Theorems.lean), degree_clauseAxiom (B0014/Anf.lean)

\begin{definition}[semantic refutations]\label{def:refutation}
Fix functions $C_0,\dots,C_{m-1}\in\Fun$, integers $a,t\ge0$ and a set $\Lines\subseteq\Fun$ of
admissible lines. An \emph{$(a,t,\Lines)$-refutation} is a finite sequence
$L_0,\dots,L_\ell\in\Fun$ with $\ell\ge0$ and $L_\ell=1$ in which every line $L_j$ satisfies one of
the following two conditions.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The line is a \emph{clause axiom line}, that is, $L_j=C_i$ for some $i\in[m]$.
\item The line is admissible, $L_j\in\Lines$, and there are sets $P\subseteq\{0,\dots,j-1\}$ with
$|P|\le a$ and $Q\subseteq[m]$ with $|Q|\le t$ such that $L_j(x)=0$ for every $x\in\Cube$ with
$L_p(x)=0$ for all $p\in P$ and $C_q(x)=0$ for all $q\in Q$.
\end{enumerate}
For a finite set $\Core\subseteq\Fun$, the \emph{core}, and an integer $u\ge0$ let
\[
\Span\Core=\Bigl\{\sum_{T\in\Core}z_TT: z_T\in\FF\Bigr\},\qquad
\Span_u\Core=\Bigl\{\sum_{T\in\Core}H_TT: H_T\in\Fun,\ \deg H_T\le u\Bigr\}.
\]
The core $\Core$ \emph{supports a binary scalar refutation of $(C_i)$ with factor degree $d$} if
$\Core\subseteq\Prods d$ and a $(2,0,\Span\Core)$-refutation exists. It \emph{supports a shared
refutation with arity $a$, $t$ side axioms, factor degree $d$ and coefficient degree $u$} if
$\Core\subseteq\Prods d$ and an $(a,t,\Span_u\Core)$-refutation exists. The \emph{size}
$\size\Core$ of $\Core$ is the number of its nonzero members.
\end{definition}
% Lean: Refutes, ScalarSpan, CoefficientSpan, BinaryScalarRefutation, SharedRefutation, productCount (B0014/Statements/Basic.lean)

\begin{lemma}[monotonicity in the factor degree]\label{lem:degmono}
Let $d\le d'$. Then $\Prods d\subseteq\Prods{d'}$. Hence a core that supports a binary scalar
refutation with factor degree $d$ supports one with factor degree $d'$, and a core that supports a
shared refutation with arity $a$, $t$ side axioms, factor degree $d$ and coefficient degree $u$
supports one with factor degree $d'$ and the same other parameters.
\end{lemma}
% Lean: lem_degmono (P0004/Theorems.lean)

\begin{proof}
A factor of degree at most $d$ has degree at most $d'$. The refutation itself does not depend on
the factor degree.
\end{proof}

\begin{proposition}[multilinear polynomials]\label{prop:depth4}
Let $f\in\Fun$ and $d\ge0$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The polynomial $\sum_A\Coef fA\prod_{i\in A}X_i$ is the unique multilinear polynomial over
$\FF$ whose evaluation on $\Cube$ is $f$.
\item Its coefficient at $\prod_{i\in A}X_i$ is $\Coef fA$, and its total degree is $\deg f$.
\item Every member of $\Prods d$ is the evaluation of a product of polynomials of total degree at
most $d$.
\item If $\Core\subseteq\Prods d$ is finite, every member of $\Span\Core$ is the evaluation of
$\sum_{T\in\Core}z_T\prod_jP_{T,j}$ with $z_T\in\FF$ and polynomials $P_{T,j}$ of total degree at
most $d$ such that $T$ is the evaluation of $\prod_jP_{T,j}$ for every $T\in\Core$, a
$\Sigma\Pi\Sigma\Pi$ expression of bottom degree $d$ whose product gates are taken from $\Core$.
\end{enumerate}
\end{proposition}
% Lean: prop_depth4, evalHom, IsMultilinear, anfPoly, polyOf, indic (P0004/Multilinear.lean)

\begin{proof}
The polynomial $\prod_{i\in A}X_i$ evaluates to $x_A$, so (i) for existence follows from
\cref{lem:anf}(ii). A multilinear polynomial is an $\FF$-combination of the $\prod_{i\in A}X_i$,
and its evaluation determines the coefficients because the monomials $x_A$ form a basis of $\Fun$,
which gives uniqueness. In (ii) the coefficient is read off, and the total degree is the largest
$|A|$ with $\Coef fA\ne0$, which is $\deg f$. For (iii), write each factor $g_j$ of a member of
$\Prods d$ as its multilinear polynomial, of total degree $\deg g_j\le d$ by (ii). Part (iv)
applies (iii) to every member of $\Core$.
\end{proof}

The size $\size\Core$ counts the distinct nonzero product gates. It counts neither lines nor
factors nor monomials, and the number of lines and the number of factors of each product are unbounded. Clause axiom lines need
not lie in the span of the core. The semantic rule with $|P|\le a$ is the semantic polynomial
calculus rule with $a$ premises, and the clause axioms indexed by $Q$ enter only as additional
premises.

\begin{definition}[random scopes]\label{def:whp}
Fix $b$ and a real $\alpha>0$, put $m=m(n)=\lfloor\alpha n\rfloor$ and $\Omega_n=\Omega(n,b,m)$, and
give $\Omega_n$ the uniform probability measure, under which the scopes $S_i$ are independent and
uniform among the $\binom nb$ scopes. A family of events $Z_n\subseteq\Omega_n$ holds \emph{with high
probability} if there are reals $\varepsilon_n$ with $\varepsilon_n\to0$ and
$|Z_n|\ge(1-\varepsilon_n)|\Omega_n|$ for every $n$. The same definition applies to the uniform
measure on the pairs $(S,\sigma)\in\Omega_n\times(\Cube)^m$.
\end{definition}
% Lean: WithHighProb, clauseCount (B0014/Statements/Main.lean)

For $n<b$ and $m\ge1$ the set $\Omega(n,b,m)$ is empty. If $|Z_n|\ge(1-\varepsilon_n)|\Omega_n|$
holds for all large $n$ with $\varepsilon_n\to0$, then $Z_n$ holds with high probability, with
$\varepsilon_n=1$ for the finitely many other $n$.
% Lean: scopes_isEmpty_withHighProb_of_card (P0004/Theorems.lean)

\subsection{Boundaries and closures}

\begin{definition}[boundaries, expansion and closures]\label{def:boundary}
Let $S$ be a scope sequence. For $J\subseteq[m]$ let $\Var(J)=\bigcup_{i\in J}S_i$, and let the
\emph{boundary} $\partial J$ be the set of $v\in[n]$ that lie in $S_i$ for exactly one $i\in J$.
The set $J$ is \emph{connected} if $J\neq\emptyset$ and for every $I$ with
$\emptyset\neq I\subsetneq J$ there are $i\in I$ and $j\in J\setminus I$ with
$S_i\cap S_j\neq\emptyset$. For a real $\xi$ and an integer $s\ge0$, the sequence $S$ is
\emph{$(s,\xi)$-expanding} if $|\partial J|\ge\xi|J|$ for all $J$ with $1\le|J|\le s$. The
\emph{boundary family} is $\Bfam(S,s)=\{\partial J: J\text{ connected},\ |J|\le s\}$, and its
\emph{weight} at $q\ge0$ is $\Wt_q(S,s)=\sum_{Y\in\Bfam(S,s)}q^{|Y|}$, a sum over distinct sets.
The \emph{closure} of $A\subseteq[n]$ is
\[
\Cl_s(A)=\bigcup\bigl\{J\subseteq[m]: |J|\le s,\ \partial J\subseteq A\bigr\}.
\]
\end{definition}
% Lean: vars, boundary, Connected, Expanding, boundaryFamily, boundaryClosure (B0014/Defs.lean), weight (B0014/Deletion.lean)

\section{Normal forms and restricted rank}\label{sec:rank}

For a set $X\subseteq\Cube$ we write $f|_X$ for the restriction of $f\in\Fun$ to $X$. Normal forms
modulo $X$ are taken with respect to a fixed order of the monomials.

\begin{definition}[keys and retained sets]\label{def:retained}
The \emph{key} of $A\subseteq[n]$ is $\kappa(A)=|A|\,2^{n}+\sum_{i\in A}2^{i}$. For
$X\subseteq\Cube$, a set $A\subseteq[n]$ is \emph{$X$-retained} if
$x_A|_X\notin\Span\{x_G|_X:\kappa(G)<\kappa(A)\}$, and $\Ret(X)$ is the set of $X$-retained sets.
\end{definition}
% Lean: monoKey, retained, RetainedOn (B0014/Defs.lean)

\begin{lemma}\label{lem:key}
The key has the following properties for all $A,A',G\subseteq[n]$ and $j\in[n]$.
\begin{enumerate}[label=(K\arabic*),leftmargin=*]
\item The map $\kappa$ is injective.
\item If $|A|<|A'|$, then $\kappa(A)<\kappa(A')$.
\item If $A\subseteq A'$, then $\kappa(A)\le\kappa(A')$.
\item If $j\notin A\cup G$ and $\kappa(G)<\kappa(A)$, then $\kappa(G\cup\{j\})<\kappa(A\cup\{j\})$.
\end{enumerate}
\end{lemma}
% Lean: monoKey_injective, monoKey_lt_of_card_lt, monoKey_insert_lt (B0014/NormalForm.lean), monoKey_le_of_subset (B0014/Reduction.lean)

\begin{proof}
Property (K2) holds because $\sum_{i\in A}2^i\le 2^n-1$. Property (K1) follows from (K2) and the
uniqueness of binary expansions, and (K3) is clear. In (K4) both keys increase by $2^n+2^j$.
\end{proof}

\begin{lemma}\label{lem:retained}
The following hold for every $X\subseteq\Cube$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The restrictions $x_A|_X$ with $A\in\Ret(X)$ are linearly independent.
\item For every $A\subseteq[n]$, the restriction $x_A|_X$ lies in
$\Span\{x_G|_X: G\in\Ret(X),\ \kappa(G)\le\kappa(A)\}$, and all these $G$ satisfy $|G|\le|A|$.
\item Every subset of $[n]$ is $\Cube$-retained.
\item The set $\Ret(X)$ is closed under taking subsets.
\end{enumerate}
\end{lemma}
% Lean: linearIndependent_retained, mem_span_retained, retainedOn_univ (B0014/NormalForm.lean), retainedOn_of_insert, retainedOn_of_subset (B0014/Downset.lean)

\begin{proof}
For (i), suppose that $\sum_{A}z_Ax_A|_X=0$ over retained sets $A$ with some $z_A\neq0$, and let
$A$ have the largest key among the sets with $z_A\neq0$. Then $x_A|_X$ lies in the span of
restrictions of monomials with smaller keys, which contradicts retention. Part (ii) follows by
strong induction on $\kappa(A)$. If $A$ is retained there is nothing to prove. Otherwise $x_A|_X$
is a combination of restrictions $x_G|_X$ with $\kappa(G)<\kappa(A)$, and each of these lies in the
required span by induction. The bound $|G|\le|A|$ follows from (K2). For (iii), a relation
$x_A=\sum_{\kappa(G)<\kappa(A)}z_Gx_G$ on $\Cube$ would give $1=0$ by comparing the coefficients at
$A$ (\cref{lem:anf}(ii)). For (iv) it suffices to show that $A\cup\{j\}\in\Ret(X)$ with $j\notin A$
implies $A\in\Ret(X)$. If $x_A|_X=\sum_{\kappa(G)<\kappa(A)}z_Gx_G|_X$, multiplication by $x_j|_X$
gives $x_{A\cup\{j\}}|_X=\sum z_Gx_{G\cup\{j\}}|_X$. Here
$\kappa(G\cup\{j\})<\kappa(A\cup\{j\})$. Indeed, if $j\in G$ then $G\cup\{j\}=G$ and
$\kappa(G)<\kappa(A)<\kappa(A\cup\{j\})$ by (K2), and if $j\notin G$ this is (K4). So
$A\cup\{j\}$ is not retained.
\end{proof}

\begin{lemma}[normal form]\label{lem:nf}
For $X\subseteq\Cube$ and $f\in\Fun$ there is a unique $g=\NF_X(f)\in\Fun$ with
$\Supp g\subseteq\Ret(X)$ and $g|_X=f|_X$. The map $\NF_X$ is linear, $\NF_X(f)$ depends only on
$f|_X$, and $\deg\NF_X(f)\le\deg f$. Moreover $\NF_X(x_A)=x_A$ for $A\in\Ret(X)$, and
$\NF_{\Cube}(x_A)=x_A$ for every $A\subseteq[n]$.
\end{lemma}
% Lean: exists_normal, eq_of_retained, normalOn_spec, normalOn_unique, normalOn_add, normalOn_smul, degree_normalOn_le, normalOn_mono_of_retained (B0014/NormalForm.lean), normalOn_congr, normalOn_zero (B0014/Reduction.lean)

\begin{proof}
We have $f|_X=\sum_A\Coef fA\,x_A|_X$, and by \cref{lem:retained}(ii) each $x_A|_X$ with
$A\in\Supp f$ is a combination of restrictions $x_G|_X$ with $G\in\Ret(X)$ and
$|G|\le|A|\le\deg f$. Writing $f|_X=\sum_Gz_Gx_G|_X$ accordingly, the function $g=\sum_Gz_Gx_G$ has
the required properties and degree at most $\deg f$. If $g$ and $g'$ both have the properties,
then $g-g'$ has support in $\Ret(X)$ and vanishes on $X$, so all its coefficients vanish by
\cref{lem:retained}(i), and $g=g'$ by \cref{lem:anf}(ii). The remaining claims follow from
uniqueness, the degree bound because the unique $g$ is the one constructed, and the last claim
together with \cref{lem:retained}(iii).
\end{proof}

\begin{lemma}\label{lem:rkcount}
Let $h\in\Fun$ and $X_h=\{x:h(x)=1\}$. Then $\Rk_k(h)$ is the number of sets $A\in\Ret(X_h)$ with
$|A|\le k$.
\end{lemma}
% Lean: restrictRank_eq, mulLeft_eq_comp, extendByZero_injective (B0014/Downset.lean)

\begin{proof}
Since $h$ takes values in $\FF=\{0,1\}$, the function $hf$ is the extension by zero of $f|_{X_h}$,
and extension by zero is injective. Hence $\Rk_k(h)=\dim(\Pol k|_{X_h})$. By \cref{lem:anf}(v) and
\cref{lem:retained}(ii), the space $\Pol k|_{X_h}$ is spanned by the restrictions $x_G|_{X_h}$ with
$G\in\Ret(X_h)$ and $|G|\le k$, which are linearly independent by \cref{lem:retained}(i).
\end{proof}

\begin{lemma}[ratio monotonicity {\cite[Lemma~4.11]{AGIPRT26}}]\label{lem:ratio}
For $h\in\Fun$ and $i\le j$,
\[
\frac{\Rk_j(h)}{\Nle nj}\le\frac{\Rk_i(h)}{\Nle ni}.
\]
\end{lemma}
% Lean: restrictRank_ratio_antitone, downset_ratio_antitone, local_lym, weighted_ratio_antitone (B0014/Downset.lean)

\begin{proof}
Let $D=\Ret(X_h)$, a down-set by \cref{lem:retained}(iv), and let $d_l$ be the number of members of
$D$ with $l$ elements. For $l\ge1$ count the pairs $(A,G)$ with $A\in D$, $|A|=l$, $G\subset A$ and
$|G|=l-1$. Each $A$ gives $l$ pairs, all with $G\in D$, and each such $G$ lies in at most $n-l+1$
sets $A$ of size $l$. Hence $l\,d_l\le(n-l+1)d_{l-1}$. Put $\rho_l=d_l/\binom nl$ for $l\le n$ and
$\rho_l=0$ for $l>n$. For $l<n$ the inequality $(l+1)d_{l+1}\le(n-l)d_l$ and the identity
$(l+1)\binom n{l+1}=(n-l)\binom nl$ give $d_{l+1}\binom nl\le d_l\binom n{l+1}$, that is,
$\rho_{l+1}\le\rho_l$. For $l\ge n$ this is trivial since $d_{l+1}=0$. By \cref{lem:rkcount},
$\Rk_j(h)=\sum_{l\le j}\rho_l\binom nl$, and $\Nle nj=\sum_{l\le j}\binom nl$. The inequality
\[
\frac{\sum_{l\le j+1}\rho_l\binom nl}{\Nle n{j+1}}\le\frac{\sum_{l\le j}\rho_l\binom nl}{\Nle nj}
\]
is equivalent to $\rho_{j+1}\binom n{j+1}\Nle nj\le\binom n{j+1}\sum_{l\le j}\rho_l\binom nl$,
which holds
because $\rho_{j+1}\le\rho_l$ for $l\le j$. Induction on $j-i$ concludes the proof.
\end{proof}

\section{Approximating products of low-degree functions}\label{sec:approx}

This section follows the approximation of Alekseev et al.\
\cite[Lemma~4.9, Lemma~4.11 and Claim~4.12]{AGIPRT26}, and \cref{prop:approx} is their Lemma~4.9
without background axioms. \Cref{lem:iterate} is the induction in its proof, and \cref{lem:binom}
contains the two binomial estimates at its end \cite[pp.~33--34]{AGIPRT26}. For a product $T$ of
functions of degree at most $w$ this section constructs a correction $\Xi$ of degree at most $rw$
such that multiplication by $T+\Xi$ has small rank on $\Pol k$. Pang's Lemmas~4.1 and~4.2
\cite[Section~4]{Pang26} concern normalised ranks and rank decrements in a different quotient
setting.

\begin{lemma}[halving]\label{lem:half}
Let $W\le\Fun$ be a subspace and let $(\phi_y)_{y\in\Idx}$ be a finite family in $\Fun$ such that
$|\Idx|\le2\,|\{y\in\Idx:\phi_y(x)=1\}|$ for every $f\in W$ and every $x$ with $f(x)\neq0$. Then
\[
|\Idx|\dim W\le2\sum_{y\in\Idx}\dim(\phi_y\cdot W).
\]
\end{lemma}
% Lean: half_rank (B0014/Approx.lean)

\begin{proof}
We use induction on $d=\dim W$, and $d=0$ is trivial. If $d\ge1$, pick $f\in W\setminus\{0\}$ and
$x$ with $f(x)=1$, and let $W'=\{g\in W:g(x)=0\}$. Then $W=W'\oplus\FF f$, $\dim W'=d-1$, and $W'$
satisfies the hypothesis. For $y$ with $\phi_y(x)=1$, every element of $\phi_yW'$ vanishes at $x$
while $(\phi_yf)(x)=1$, so $\dim(\phi_yW)\ge\dim(\phi_yW')+1$. For the other $y$,
$\dim(\phi_yW)\ge\dim(\phi_yW')$. Summing, and using the hypothesis at $(f,x)$ and the induction
hypothesis,
\[
2\sum_y\dim(\phi_yW)\ge2\sum_y\dim(\phi_yW')+2|\{y:\phi_y(x)=1\}|\ge|\Idx|(d-1)+|\Idx|=|\Idx|d.
\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:halfcount}
If $g_1,\dots,g_\varsigma\in\Fun$ and $g_j(x)=1$ for some $j$, then exactly half of the vectors
$y\in\FF^\varsigma$ satisfy $\sum_iy_ig_i(x)=1$.
\end{lemma}
% Lean: card_half (B0014/Approx.lean)

\begin{proof}
Changing the $j$-th coordinate of $y$ is an involution of $\FF^\varsigma$ that adds $g_j(x)=1$ to $\sum_iy_ig_i(x)$, so it
exchanges the two classes.
\end{proof}

\begin{lemma}[one round]\label{lem:oneround}
Let $w\le k$, let $g_1,\dots,g_\varsigma\in\Fun$ have degree at most $w$, let $T=g_1\cdots g_\varsigma$, and let
$h\in\Fun$ be such that $T(x)=0$ whenever $h(x)=1$. Then there is $\phi\in\Fun$ with
$\deg\phi\le w$ such that $T(x)=0$ whenever $\phi(x)=1$, and
\[
\Rk_k\bigl(h(1+\phi)\bigr)\le\Bigl(1-\frac{\Nle n{k-w}}{2\Nle nk}\Bigr)\Rk_k(h).
\]
\end{lemma}
% Lean: one_round (B0014/Approx.lean)

\begin{proof}
For $y\in\Idx=\FF^\varsigma$ let $\phi_y=\sum_jy_j(1+g_j)$, so that $\deg\phi_y\le w$, and let
$W=h\cdot\Pol{k-w}$. If $f=hf'\in W$ and $f(x)\ne0$, then $h(x)=1$, so $T(x)=0$, so $g_j(x)=0$ and
$(1+g_j)(x)=1$ for some $j$, and by \cref{lem:halfcount} exactly $|\Idx|/2$ of the vectors $y$
satisfy $\phi_y(x)=1$. \Cref{lem:half} gives $|\Idx|\dim W\le2\sum_y\dim(\phi_yW)$, so some $y$ has
$\dim W\le2\dim(\phi_yW)$, and we put $\phi=\phi_y$. If $g_j(x)\ne0$ for all $j$, then
$(1+g_j)(x)=0$ for all $j$ and $\phi(x)=0$, which is the second property. Let $V=h\cdot\Pol k$,
$U'=\phi\cdot W$ and $\Phi(f)=(1+\phi)f$. Then $U'\subseteq V$, since $\phi\cdot hf'=h\cdot(\phi
f')$ with $\deg(\phi f')\le k$, and $U'\subseteq\ker\Phi$, since $(1+\phi)\phi=0$ pointwise in
$\FF$. Rank--nullity for $\Phi|_V$ gives
$\dim\Phi(V)\le\dim V-\dim U'\le\dim V-\tfrac12\dim W$. Finally $\Phi(V)=h(1+\phi)\cdot\Pol k$,
$\dim V=\Rk_k(h)$, and $\dim W=\Rk_{k-w}(h)\ge\frac{\Nle n{k-w}}{\Nle nk}\Rk_k(h)$ by
\cref{lem:ratio}.
\end{proof}

\begin{lemma}[iteration]\label{lem:iterate}
Let $w\le k$, let $g_1,\dots,g_\varsigma\in\Fun$ have degree at most $w$, let $T=\prod_jg_j$, let
$\theta=\Nle n{k-w}/(2\Nle nk)$ and let $r\ge0$. There is $\Xi\in\Fun$ with $\deg\Xi\le rw$ such that
$T(x)=0$ whenever $(T+\Xi)(x)=1$, and $\Rk_k(T+\Xi)\le(1-\theta)^r\Nle nk$.
\end{lemma}
% Lean: product_approx_aux (B0014/Approx.lean)

\begin{proof}
For $r=0$ take $\Xi=1$, of degree $0$. If $T(x)+1=1$ then $T(x)=0$, and $\Rk_k(T+1)\le\dim\Pol k=\Nle nk$. Given
$\Xi$ for $r$, apply \cref{lem:oneround} to $h=T+\Xi$, obtain $\phi$, and put
$\Xi'=\Xi(1+\phi)$, of degree at most $rw+w$. Pointwise $T+\Xi(1+\phi)=(T+\Xi)(1+\phi)$. Indeed, if
$\phi(x)=1$ both sides equal $T(x)=0$, and if $\phi(x)=0$ both sides equal $(T+\Xi)(x)$. If
$(T+\Xi')(x)=1$, then $(T+\Xi)(x)=1$, so $T(x)=0$. Finally
\[
\Rk_k(T+\Xi')=\Rk_k\bigl((T+\Xi)(1+\phi)\bigr)\le(1-\theta)\Rk_k(T+\Xi)\le(1-\theta)^{r+1}\Nle nk,
\]
where $0\le1-\theta$ because $\Nle n{k-w}\le\Nle nk$.
\end{proof}

\begin{lemma}\label{lem:binom}
The following bounds hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item If $3k\le n$, then $\Nle nk\le2\binom nk$.
\item If $n\ge1$ and $2w\le k\le n$, then $\bigl(\frac k{2n}\bigr)^w\binom nk\le\binom n{k-w}$.
\end{enumerate}
\end{lemma}
% Lean: binomSum_le_nat, choose_sub_ratio (B0014/Approx.lean)

\begin{proof}
Part (i) follows by induction on $k$ from
$\Nle n{k+1}=\Nle nk+\binom n{k+1}\le2\binom nk+\binom n{k+1}\le2\binom n{k+1}$. The last step
holds because $2\binom nk(k+1)\le\binom nk(n-k)=\binom n{k+1}(k+1)$ when $2(k+1)\le n-k$, which
follows from $3(k+1)\le n$. Part (ii) follows by induction on $w$. With $i=k-(w+1)$ we have
$i+1=k-w\ge k/2$, so $k(n-i)\le kn\le2n(i+1)$. Multiplying by $\binom n{i+1}$ and using
$\binom n{i+1}(i+1)=\binom ni(n-i)$ gives $\frac k{2n}\binom n{i+1}\le\binom ni$. Hence
\[
\Bigl(\frac k{2n}\Bigr)^{w+1}\binom nk\le\frac k{2n}\binom n{k-w}=\frac k{2n}\binom n{i+1}\le
\binom n{k-w-1}.\qedhere
\]
\end{proof}

\begin{proposition}[product approximation]\label{prop:approx}
Let $n\ge1$, $2w\le k$, $3k\le n$, $r\ge0$ and $T\in\Prods w$. There is $\Xi\in\Fun$ with $\deg\Xi\le rw$ and
\[
\Rk_k(T+\Xi)\le2\binom nk\exp\Bigl(-\frac r4\Bigl(\frac k{2n}\Bigr)^w\Bigr).
\]
\end{proposition}
% Lean: product_approx (B0014/Approx.lean)

\begin{proof}
Take $\Xi$ from \cref{lem:iterate}, and let $\beta=(k/2n)^w$. By \cref{lem:binom},
\[
\frac\beta4\cdot2\Nle nk\le\frac\beta4\cdot4\binom nk=\beta\binom nk\le\binom n{k-w}\le\Nle n{k-w},
\]
so $\theta\ge\beta/4$, and $\theta\le1$. Then $(1-\theta)^r\le e^{-r\theta}\le e^{-r\beta/4}$, and
$\Nle nk\le2\binom nk$.
\end{proof}

\section{The pseudo-reduction operator}\label{sec:reduction}

The operator of this section is the operator of Alekhnovich and Razborov \cite{AlekhnovichRazborov03}
in the form of Mik\v{s}a and Nordstr\"om \cite{MiksaNordstrom24}, as used in
\cite[Definition~5.2 and Lemma~5.3]{AGIPRT26}. It maps a monomial $x_A$ to its normal form modulo
the satisfying set of the closure of $A$. One distinction matters. \Cref{lem:redmul} proves the
multiplication identity $\Red(x_i\Red(f))=\Red(x_if)$ under the condition $\deg f+1\le B$, whereas
the closure condition of \cite[Definition~4.1]{AGIPRT26} is formulated under the possibly weaker
condition $\deg(x_if)\le B$. We prove exactly the property that the later argument uses.

\subsection{Boundaries, closures and locality of normal forms}

\begin{lemma}\label{lem:support}
Let $S$ be a scope sequence, $J,K\subseteq[m]$ and $A\subseteq[n]$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item If $J\subseteq K$, $v\in\partial K$ and $v\in\Var(J)$, then $v\in\partial J$.
\item If $\partial J\subseteq A$ and $\partial K\subseteq A$, then $\partial(J\cup K)\subseteq A$.
\item If $\partial J\subseteq A$ and every $v\in\partial K$ lies in $A$ or in $\Var(J)$, then
$\partial(J\cup K)\subseteq A$.
\item If $J\subseteq K$, $\partial J\subseteq A$ and $\partial K\not\subseteq A$, then there is
$v\in\partial K\setminus A$ with $v\notin\Var(J)$.
\end{enumerate}
\end{lemma}
% Lean: persists, union_closed, absorb, fresh_leaf (B0014/Support.lean), mem_boundary_iff, boundary_subset_iff (B0014/Reduction.lean)

\begin{proof}
For (i), the unique clause of $K$ that contains $v$ is the clause of $J$ that contains $v$, and no
other clause of $J\subseteq K$ contains $v$. For (iii), let $v\in\partial(J\cup K)$. If
$v\in\Var(J)$, then $v\in\partial J\subseteq A$ by (i). Otherwise the unique clause containing $v$
lies in $K$, so $v\in\partial K$ by (i), and $v\in A$ by hypothesis. Part (ii) is a special case of
(iii). For (iv), take $v\in\partial K\setminus A$. If $v\in\Var(J)$, then $v\in\partial J\subseteq A$
by (i), a contradiction.
\end{proof}

\begin{lemma}[closure]\label{lem:closure}
Let $s,B\ge0$ be integers, let $S$ be $(s,\xi)$-expanding, $B+1\le\xi s/2$ and $|A|\le B+1$. Then
$2|\Cl_s(A)|\le s$ and
$\partial\Cl_s(A)\subseteq A$. Moreover $\Cl_s$ is monotone, and every $K$ with $|K|\le s$ and
$\partial K\subseteq A$ satisfies $K\subseteq\Cl_s(A)$.
\end{lemma}
% Lean: boundaryClosure_spec, card_mul_two_le, subset_boundaryClosure, boundaryClosure_subset (B0014/Reduction.lean)

\begin{proof}
The last two claims are immediate from the definition. Since $B+1\ge1$, we have $\xi>0$. If
$J\neq\emptyset$, $|J|\le s$ and $\partial J\subseteq A$, then
$\xi|J|\le|\partial J|\le|A|\le B+1\le\xi s/2$, so $2|J|\le s$, and this holds trivially for
$J=\emptyset$. The closure $\Cl_s(A)$ is the union of the finitely many $J$ with $|J|\le s$ and
$\partial J\subseteq A$. If $J_1$ and $J_2$ satisfy $2|J_1|\le s$, $2|J_2|\le s$,
$\partial J_1\subseteq A$ and $\partial J_2\subseteq A$, then $|J_1\cup J_2|\le s$ and
$\partial(J_1\cup J_2)\subseteq A$ by \cref{lem:support}(ii), so $2|J_1\cup J_2|\le s$ by what we
have just shown. Induction over the union gives the claim, and the empty union satisfies it.
\end{proof}

From now on a sign sequence $\sigma$ is fixed, and $C_i$ and $\Sat$ refer to $(S,\sigma)$.

\begin{lemma}[leaf substitution]\label{lem:leaf}
Let $A\subseteq[n]$ and $J_0\subseteq[m]$ with $\partial J_0\subseteq A$ be such that every $K$ with
$|K|\le s$ and $\partial K\subseteq A$ satisfies $K\subseteq J_0$. For every $K\supseteq J_0$ with
$|K|\le s$ there are $V\subseteq[n]$ with $V\cap(A\cup\Var(J_0))=\emptyset$ and $\rho\in\Cube$ such
that $\Subst xV\rho\in\Sat(K)$ for every $x\in\Sat(J_0)$.
\end{lemma}
% Lean: exists_leaf_substitution (B0014/Reduction.lean)

\begin{proof}
We use induction on $|K\setminus J_0|$. If $K=J_0$, take $V=\emptyset$. Otherwise
$\partial K\not\subseteq A$, since $\partial K\subseteq A$ would give $K\subseteq J_0$. By
\cref{lem:support}(iv) there is $v\in\partial K\setminus A$ with $v\notin\Var(J_0)$. Let $i\in K$
be the unique clause of $K$ with $v\in S_i$, so that $i\notin J_0$. Apply the induction hypothesis
to $K'=K\setminus\{i\}\supseteq J_0$ to obtain $V'$ and $\rho'$, set $V=V'\cup\{v\}$, and let $\rho$
agree with $\rho'$ except that $\rho_v=1-\sigma_i(v)$. For $x\in\Sat(J_0)$ let $y=\Subst xV\rho$.
Then $y_v\neq\sigma_i(v)$, so $C_i(y)=0$. For $j\in K'$ we have $v\notin S_j$, and $y$ agrees with
$\Subst x{V'}{\rho'}\in\Sat(K')$ on $S_j$, so $C_j(y)=0$.
\end{proof}

\begin{lemma}\label{lem:nfsupport}
For $A\subseteq[n]$ and $J\subseteq[m]$, every member of $\Supp\NF_{\Sat(J)}(x_A)$ is a subset of
$A\cup\Var(J)$.
\end{lemma}
% Lean: support_normalOn_mono, normalOn_notMem, anfCoeff_update (B0014/Reduction.lean)

\begin{proof}
Let $v\notin A\cup\Var(J)$, $X=\Sat(J)$, $g=\NF_X(x_A)$ and $g'(x)=g(\Subst x{\{v\}}{0})$. By the
definition of coefficients, $\Coef{g'}G=\sum_{\tau\subseteq G}g(\mathbf 1_{\tau\setminus\{v\}})$,
which equals $\Coef gG$ if $v\notin G$ and vanishes if $v\in G$, by pairing $\tau$ with
$\tau\triangle\{v\}$. So $\Supp g'\subseteq\Supp g\subseteq\Ret(X)$. The clauses of $J$ do not
involve $v$, so $X$ is closed under $x\mapsto\Subst x{\{v\}}0$, and $x_A$ is invariant under this
map. Hence $g'(x)=x_A(\Subst x{\{v\}}0)=x_A(x)$ for $x\in X$. By the uniqueness in \cref{lem:nf},
$g'=g$, so no member of $\Supp g$ contains $v$.
\end{proof}

\begin{lemma}\label{lem:substret}
Let $X,Y\subseteq\Cube$, $V\subseteq[n]$ and $\rho\in\Cube$ with $\Subst xV\rho\in Y$ for all
$x\in X$. If $G\cap V=\emptyset$ and $G\in\Ret(X)$, then $G\in\Ret(Y)$.
\end{lemma}
% Lean: retainedOn_of_subst, mono_subst (B0014/Reduction.lean)

\begin{proof}
Suppose that $x_G|_Y=\sum_{\kappa(E)<\kappa(G)}z_Ex_E|_Y$, and evaluate at $\Subst xV\rho$ for
$x\in X$. We have $x_G(\Subst xV\rho)=x_G(x)$ as $G\cap V=\emptyset$, and
$x_E(\Subst xV\rho)=x_{E\cap V}(\rho)\,x_{E\setminus V}(x)$. So $x_G|_X$ is a combination of the
restrictions $x_{E\setminus V}|_X$, where $\kappa(E\setminus V)\le\kappa(E)<\kappa(G)$ by (K3), and
$G\notin\Ret(X)$.
\end{proof}

\begin{lemma}[locality]\label{lem:local}
Let $S$ be $(s,\xi)$-expanding, $B+1\le\xi s/2$, $|A|\le B+1$, $\Cl_s(A)\subseteq K$ and
$|K|\le s$. Then $\NF_{\Sat(K)}(x_A)=\NF_{\Sat(\Cl_s(A))}(x_A)$.
\end{lemma}
% Lean: normalOn_local (B0014/Reduction.lean)

\begin{proof}
Let $J_0=\Cl_s(A)$. By \cref{lem:closure}, $J_0$ satisfies the hypotheses of \cref{lem:leaf}, and
we take $V$ and $\rho$ for $K$. Let $g=\NF_{\Sat(J_0)}(x_A)$. Each $G\in\Supp g$ is a subset of
$A\cup\Var(J_0)$ by \cref{lem:nfsupport}, hence $G\cap V=\emptyset$, and $G\in\Ret(\Sat(J_0))$, so
$G\in\Ret(\Sat(K))$ by \cref{lem:substret}. As $\Sat(K)\subseteq\Sat(J_0)$, the function $g$ agrees
with $x_A$ on $\Sat(K)$, and the uniqueness in \cref{lem:nf} gives the claim.
\end{proof}

\subsection{The operator}

\begin{definition}[pseudo-reduction operator]\label{def:reduction}
For a scope sequence $S$, a sign sequence $\sigma$ and integers $s,B\ge0$, the linear map
$\Red=\Red_{S,\sigma,s,B}\colon\Fun\to\Fun$ is
\[
\Red(f)=\sum_{|A|\le B}\Coef fA\;\NF_{\Sat(\Cl_s(A))}(x_A).
\]
\end{definition}
% Lean: reduce (B0014/Defs.lean)

\begin{lemma}[identity on boundary-free sets]\label{lem:redid}
Let $S$ be any scope sequence, $\sigma$ any sign sequence and $s,B\ge0$ any integers. If $|A|\le B$
and no member of $\Bfam(S,s)$ is a subset of $A$, then $\Red(x_A)=x_A$.
\end{lemma}
% Lean: lem_redid (P0004/Theorems.lean), boundaryClosure_eq_empty (B0014/Reduction.lean)

\begin{proof}
We show that $\Cl_s(A)=\emptyset$. Then \cref{def:reduction} and \cref{lem:nf} give
$\Red(x_A)=\NF_{\Cube}(x_A)=x_A$.
Otherwise some nonempty $Q\subseteq[m]$ has $|Q|\le s$ and $\partial Q\subseteq A$, and we choose
such a $Q$ of minimum size. If $Q$ were not connected, there would be $I$ with
$\emptyset\ne I\subsetneq Q$ such that no clause of $I$ shares a variable with a clause of
$Q\setminus I$. Then $\partial I\subseteq\partial Q$. Indeed, let $v\in\partial I$ lie in $S_i$
with $i\in I$, and let $v\in S_j$ with $j\in Q$. If $j\in I$ then $j=i$, and $j\notin I$ is
impossible. So $I$ would be a smaller set with the same properties. Hence $Q$ is connected,
$\partial Q\in\Bfam(S,s)$ and $\partial Q\subseteq A$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:redbasic}
Let $S$ be any scope sequence, $\sigma$ any sign sequence and $s,B\ge0$ any integers. The map
$\Red$ is linear, $\Red(x_A)=\NF_{\Sat(\Cl_s(A))}(x_A)$ if $|A|\le B$, $\Red(x_A)=0$ if $|A|>B$, and $\Red(f)=\sum_A\Coef fA\Red(x_A)$. If $\deg f\le B$ and $K\subseteq[m]$ satisfies
$\NF_{\Sat(\Cl_s(G))}(x_G)=\NF_{\Sat(K)}(x_G)$ for all $G\in\Supp f$, then
$\Red(f)=\NF_{\Sat(K)}(f)$.
\end{lemma}
% Lean: lem_redbasic (P0004/Theorems.lean)

\begin{proof}
Linearity and the formula for $x_A$ follow from \cref{lem:anf}(i) and~(ii). For the last claim,
$f=\sum_{G\in\Supp f}\Coef fG\,x_G$ with $|G|\le B$ for all these $G$, and $\NF_{\Sat(K)}$ is
linear.
\end{proof}

In the rest of this section $S$, $\sigma$, the integers $s,B$ and a real $\xi$ are fixed such that
$S$ is $(s,\xi)$-expanding and $B+1\le\xi s/2$.

\begin{lemma}[axioms reduce to zero]\label{lem:redaxiom}
If $b\le B$, then $\Red(C_i)=0$ for every $i\in[m]$.
\end{lemma}
% Lean: reduce_axiom (B0014/Reduction.lean)

\begin{proof}
We have $s\ge1$, since $s=0$ would give $B+1\le0$. Let $K=\Cl_s(S_i)$. As $|S_i|=b\le B+1$,
\cref{lem:closure} gives $|K|\le s/2$. Since $\partial\{i\}=S_i$ and $1\le s$, we have $i\in K$. By
\cref{lem:anf}(iv), $\deg C_i\le b\le B$ and every $G\in\Supp C_i$ satisfies $G\subseteq S_i$, hence
$|G|\le B+1$ and $\Cl_s(G)\subseteq K$, and \cref{lem:local} gives
$\NF_{\Sat(\Cl_s(G))}(x_G)=\NF_{\Sat(K)}(x_G)$. By \cref{lem:redbasic},
$\Red(C_i)=\NF_{\Sat(K)}(C_i)=\NF_{\Sat(K)}(0)=0$, since $C_i$ vanishes on $\Sat(K)$.
\end{proof}

\begin{lemma}[multiplication]\label{lem:redmul}
The following hold for every $i\in[n]$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item If $|A|+1\le B$, then $\Red(x_i\Red(x_A))=\Red(x_ix_A)$.
\item If $\deg f+1\le B$, then $\Red(x_i\Red(f))=\Red(x_if)$.
\end{enumerate}
\end{lemma}
% Lean: reduce_mono_mul_reduce, reduce_mono_mul_reduce_of_degree (B0014/Reduction.lean)

\begin{proof}
For (i), let $g=\Red(x_A)=\NF_{\Sat(\Cl_s(A))}(x_A)$ and $K=\Cl_s(\{i\}\cup A)$. By
\cref{lem:closure}, $\partial\Cl_s(A)\subseteq A$, $2|\Cl_s(A)|\le s$ and $2|K|\le s$. By
\cref{lem:nf,lem:nfsupport}, every $G\in\Supp g$ satisfies $G\subseteq A\cup\Var(\Cl_s(A))$ and
$|G|\le|A|$. Every $E\in\Supp(x_ig)$ has the form $\{i\}\cup G$ with $G\in\Supp g$, by the proof of
\cref{lem:anf}(iii), so $|E|\le B$. Let $U=\Cl_s(A)\cup\Cl_s(E)$. Both parts have at most $s/2$
elements, the second by \cref{lem:closure} since $|E|\le B$, so $|U|\le s$. Moreover
$\partial U\subseteq\{i\}\cup A$ by \cref{lem:support}(iii), because $\partial\Cl_s(A)\subseteq A$
and each $v\in\partial\Cl_s(E)$ lies in $E=\{i\}\cup G$ and hence equals $i$, lies in $A$, or lies
in $\Var(\Cl_s(A))$. So $U\subseteq K$, in particular $\Cl_s(E)\subseteq K$, and \cref{lem:local}
gives $\NF_{\Sat(\Cl_s(E))}(x_E)=\NF_{\Sat(K)}(x_E)$. Since $\deg(x_ig)\le|A|+1\le B$,
\cref{lem:redbasic} gives $\Red(x_ig)=\NF_{\Sat(K)}(x_ig)$. Also
$\Red(x_ix_A)=\Red(x_{\{i\}\cup A})=\NF_{\Sat(K)}(x_ix_A)$. Finally $\Cl_s(A)\subseteq K$, so
$\Sat(K)\subseteq\Sat(\Cl_s(A))$, where $g=x_A$. Thus $x_ig=x_ix_A$ on $\Sat(K)$, and the two normal
forms coincide.

For (ii), $x_i\Red(f)=\sum_A\Coef fA\,x_i\Red(x_A)$ and $x_if=\sum_A\Coef fA\,x_ix_A$. Apply $\Red$
and (i) to each $A\in\Supp f$, which has $|A|+1\le B$.
\end{proof}

\begin{lemma}[ideal property]\label{lem:redideal}
If $\Red(f)=0$ and $\deg g+\deg f\le B$, then $\Red(gf)=0$.
\end{lemma}
% Lean: reduce_mono_mul_eq_zero, reduce_mul_zero (B0014/Reduction.lean)

\begin{proof}
First, $\Red(x_Ef)=0$ for every $E$ with $|E|+\deg f\le B$, by induction on $|E|$. The case
$E=\emptyset$ is the hypothesis. For $E'=E\cup\{i\}$ with $i\notin E$ we have
$\deg(x_Ef)+1\le|E|+\deg f+1\le B$, so \cref{lem:redmul}(ii) gives
$\Red(x_{E'}f)=\Red(x_i\cdot x_Ef)=\Red(x_i\Red(x_Ef))=\Red(0)=0$. Then
$gf=\sum_E\Coef gE\,x_Ef$, and each $E\in\Supp g$ has $|E|+\deg f\le B$.
\end{proof}

\subsection{Masking a refutation}

\begin{lemma}[cover]\label{lem:cover}
Let $(F_j)_{j\in J}$ be a finite family in $\Fun$ with $\Red(F_j)=0$ for all $j$, and let $F\in\Fun$
be such that $F_j(x)\neq0$ for some $j\in J$ whenever $F(x)\neq0$, and
$\deg F+\sum_{j\in J}\deg F_j\le B$. Then $\Red(F)=0$.
\end{lemma}
% Lean: reduce_of_cover (B0014/Finite.lean)

\begin{proof}
We use induction on $|J|$, for all $F$ simultaneously. If $J=\emptyset$, then $F=0$. Otherwise pick
$i\in J$. Pointwise in $\FF$ we have $F=FF_i+(1+F_i)F$, as one checks for $F_i(x)\in\{0,1\}$.
\Cref{lem:redideal} with $g=F$ and $f=F_i$ gives $\Red(FF_i)=0$. Put $F'=(1+F_i)F$. Then
$\deg F'\le\deg F_i+\deg F$, so $\deg F'+\sum_{j\in J\setminus\{i\}}\deg F_j\le B$. If
$F'(x)\ne0$, then $F(x)\ne0$ and $F_i(x)=0$, so $F_j(x)\neq0$ for some $j\in J\setminus\{i\}$. By
induction $\Red(F')=0$, and $\Red(F)=0$ by linearity.
\end{proof}

\begin{lemma}[mask]\label{lem:mask}
Assume $b\le B$. Let $f\in\Fun$, $\Lines\subseteq\Fun$ and integers $a,t,\Delta$ be such that
$\deg(fC_i)\le\Delta$ and $\Red(fC_i)=0$ for every $i$, $\deg(fg)\le\Delta$ for every $g\in\Lines$,
and $(a+1)\Delta+bt\le B$. If an $(a,t,\Lines)$-refutation of $(C_i)$ exists, then $\Red(f)=0$.
\end{lemma}
% Lean: mask_refutes (B0014/Finite.lean)

\begin{proof}
Let $L_0,\dots,L_\ell$ be the refutation. We show by strong induction on $j$ that
$\deg(fL_j)\le\Delta$ and $\Red(fL_j)=0$. For a clause axiom line this is the hypothesis. Let $L_j$
be an admissible line with sets $P$ and $Q$. Then $L_j\in\Lines$ gives the degree bound. We apply
\cref{lem:cover} to $F=fL_j$ and to the family consisting of the functions $fL_p$ for $p\in P$ and
$C_q$ for $q\in Q$, indexed by the disjoint union of $P$ and $Q$. These functions satisfy $\Red=0$
by induction and by \cref{lem:redaxiom}. If $f(x)L_j(x)\ne0$, then $f(x)\neq0$ and $L_j(x)\neq0$,
so by the semantic condition some $L_p(x)$ is nonzero, and then $f(x)L_p(x)\neq0$, or some $C_q(x)$
is nonzero. The degree sum is at most $\Delta+|P|\Delta+|Q|b\le(a+1)\Delta+bt\le B$ by
\cref{lem:anf}(iv). Hence $\Red(fL_j)=0$. For $j=\ell$, $L_\ell=1$ gives $\Red(f)=0$.
\end{proof}

\section{The rank defect and the finite inequality}\label{sec:finite}

This section proves the deterministic core of the lower bounds. \Cref{lem:rank} bounds the rank of
the operator below through a count of sets that avoid a family of sets, and \cref{prop:finite}
combines it with the product approximation and the masking lemma.

\subsection{Counting sets that avoid a family}

Let $U$ be a finite set with $|U|=N$ and let $\Hyp$ be a family of nonempty subsets of $U$. For
$i\ge0$ let $\Good_i$ be the set of $i$-element subsets of $U$ that contain no member of $\Hyp$.
For reals $\vartheta,q\ge0$ put
\[
\lambda(\vartheta)=\sum_{Y\in\Hyp}|Y|\vartheta^{|Y|-1},\qquad\Wt_q(\Hyp)=\sum_{Y\in\Hyp}q^{|Y|}.
\]
In this notation $\Wt_q(S,s)=\Wt_q(\Bfam(S,s))$. For a random set containing each element of $U$
independently with probability $q$, the Harris--Kleitman inequality bounds the probability of
containing no member of $\Hyp$ below by $\prod_{Y\in\Hyp}(1-q^{|Y|})$ \cite{Harris60,Kleitman66}.
\Cref{lem:deletion} is a version of this bound for sets of fixed size. Balogh, Morris, Samotij and
Warnke prove a hypergeometric version of the FKG inequality for uniformly random sets of fixed size
\cite[Lemma~3.2]{BMSW13}.

\begin{lemma}\label{lem:delstep}
The count $|\Good_0|$ equals $1$, and for $0\le i\le N$,
\[
(N-i)|\Good_i|\le(i+1)|\Good_{i+1}|+\sum_{Y\in\Hyp,\,|Y|\le i+1}|Y|\,|\Good_{i+1-|Y|}|.
\]
\end{lemma}
% Lean: LayerDeletion.zero, LayerDeletion.step, LayerDeletion.step_real (B0014/Deletion.lean)

\begin{proof}
The empty set contains no nonempty set. Count the pairs $(A,v)$ with $A\in\Good_i$ and
$v\in U\setminus A$, of which there are $(N-i)|\Good_i|$. If $A\cup\{v\}\in\Good_{i+1}$, the pair
is $(A'\setminus\{v\},v)$ with $A'\in\Good_{i+1}$ and $v\in A'$, and there are at most
$(i+1)|\Good_{i+1}|$ such pairs. Otherwise some $Y\in\Hyp$ satisfies $Y\subseteq A\cup\{v\}$. As
$A$ contains no member of $\Hyp$, we have $v\in Y$ and $|Y|\le i+1$, the set
$G=(A\cup\{v\})\setminus Y\subseteq A$ belongs to $\Good_{i+1-|Y|}$, and $A=G\cup(Y\setminus\{v\})$.
Such pairs are therefore determined by triples $(Y,G,v)$ with $v\in Y$, and there are at most
$\sum_Y|Y|\,|\Good_{i+1-|Y|}|$ of them.
\end{proof}

\begin{lemma}\label{lem:dellevel}
Let $\vartheta,\delta\ge0$ with $\lambda(\vartheta)\le N\delta/2$, and let $4i\le N$ be such that
$|\Good_j|\le\vartheta|\Good_{j+1}|$ for all $j<i$. Then
$(N-i)(1-\delta)|\Good_i|\le(i+1)|\Good_{i+1}|$.
\end{lemma}
% Lean: LayerDeletion.one_level, LayerDeletion.back (B0014/Deletion.lean)

\begin{proof}
Iterating the hypothesis gives $|\Good_{i-l}|\le\vartheta^l|\Good_i|$ for $l\le i$. For $Y\in\Hyp$
with $|Y|\le i+1$ this yields $|\Good_{i+1-|Y|}|\le\vartheta^{|Y|-1}|\Good_i|$, so the sum in
\cref{lem:delstep} is at most $\lambda(\vartheta)|\Good_i|\le\frac{N\delta}2|\Good_i|\le
(N-i)\delta|\Good_i|$, as $i\le N/2$. Rearranging gives the claim.
\end{proof}

\begin{lemma}\label{lem:deletion}
Let $k\ge1$ with $4k\le N$, let $q>0$ with $qN=4k$, and suppose that $\Wt_q(\Hyp)\le k/2$. Then
\[
|\Good_k|\ge\binom Nk e^{-\Wt_q(\Hyp)}.
\]
\end{lemma}
% Lean: LayerDeletion.backward, LayerDeletion.layers, LayerDeletion.charge, LayerDeletion.exp_loss, LayerDeletion.weighted (B0014/Deletion.lean)

\begin{proof}
Write $\omega=\Wt_q(\Hyp)$, $\delta=\omega/(2k)\in[0,\frac14]$ and $\vartheta=q/2$, so that
$2k=\vartheta N$. For each $Y\in\Hyp$,
$2\vartheta|Y|\vartheta^{|Y|-1}=2|Y|\vartheta^{|Y|}\le(2\vartheta)^{|Y|}$ because
$|Y|\le2^{|Y|-1}$. Hence $q\lambda(\vartheta)\le\omega$ and
$\lambda(\vartheta)\le\omega/q=N\omega/(4k)=N\delta/2$.

We show first that $|\Good_i|\le\vartheta|\Good_{i+1}|$ for $i<k$, by strong induction on $i$. By the
induction hypothesis \cref{lem:dellevel} applies at $i$, since $4i\le N$, and it gives
$(N-i)(1-\delta)|\Good_i|\le(i+1)|\Good_{i+1}|$. Since $N-i\ge\frac34N$ and $1-\delta\ge\frac34$, we
have $(N-i)(1-\delta)\ge N/2$, so $i+1\le k=\vartheta N/2\le\vartheta(N-i)(1-\delta)$. Thus
$(i+1)|\Good_i|\le\vartheta(N-i)(1-\delta)|\Good_i|\le\vartheta(i+1)|\Good_{i+1}|$.

Next we show that $|\Good_i|\ge\binom Ni(1-\delta)^i$ for $i\le k$. For $i=0$ this is
$|\Good_0|=1$. For $i<k$, \cref{lem:dellevel} together with the first claim and the identity
$(i+1)\binom N{i+1}=(N-i)\binom Ni$ gives
\[
(i+1)|\Good_{i+1}|\ge(N-i)(1-\delta)\binom Ni(1-\delta)^i=(i+1)\binom N{i+1}(1-\delta)^{i+1}.
\]
Finally $e^{-2\delta}\le1-\delta$ for $0\le\delta\le\frac14$, since
$(1-\delta)e^{2\delta}\ge(1-\delta)(1+2\delta)=1+\delta-2\delta^2\ge1$. So
$(1-\delta)^k\ge e^{-2\delta k}=e^{-\omega}$.
\end{proof}

\subsection{The rank of the operator}

The following lemma is the new ingredient of the lower bounds.

\begin{lemma}[rank of the operator]\label{lem:rank}
Let $\xi>0$, let $S$ be $(s,\xi)$-expanding, let $\sigma$ be a sign sequence, and let $k$ and $B$ be
integers with $1\le k\le B$ and $4k\le n$ such that $\Wt_{4k/n}(S,s)\le k/2$. Then the restriction
of $\Red=\Red_{S,\sigma,s,B}$ to $\Pol k$ has rank at least $\binom nk\exp\bigl(-\Wt_{4k/n}(S,s)\bigr)$.
\end{lemma}
% Lean: lem_rank (P0004/Theorems.lean), count_le_rank (B0014/Reduction.lean), boundaryFamily_card_pos (B0014/Finite.lean), LayerDeletion.weighted (B0014/Deletion.lean)

\begin{proof}
Every member of $\Bfam(S,s)$ is nonempty, since $|\partial J|\ge\xi|J|>0$ for every connected $J$
with $|J|\le s$. \Cref{lem:deletion} with $U=[n]$, $\Hyp=\Bfam(S,s)$ and $q=4k/n$ gives at least
$\binom nk\exp(-\Wt_{4k/n}(S,s))$ sets $A$ of size $k$ that contain no member of $\Bfam(S,s)$. For
each of them $\Red(x_A)=x_A$ by \cref{lem:redid}, since $k\le B$, and these monomials lie in
$\Pol k$ and are linearly independent. They lie in the image of $\Pol k$ under $\Red$.
\end{proof}

\Cref{lem:rank} needs no relation between $B$ and $s$, since \cref{lem:redid} holds for all
$S$, $\sigma$, $s$ and $B$.

\subsection{The rank budget and the finite inequality}

\begin{lemma}[rank budget {\cite[Lemma~4.8]{AGIPRT26}}]\label{lem:budget}
Let $V_0$ be a finite-dimensional vector space, and let $\Phi_0\colon V_0\to W_0$ and
$\Phi_j\colon V_0\to W_j$ for $j$ in a finite set $\Idx$ be linear maps with
$\bigcap_{j\in\Idx}\ker\Phi_j\subseteq\ker\Phi_0$. Then
$\operatorname{rank}\Phi_0\le\sum_{j\in\Idx}\operatorname{rank}\Phi_j$.
\end{lemma}
% Lean: lem_budget (P0004/Theorems.lean)

\begin{proof}
Let $\Phi=(\Phi_j)_{j\in\Idx}\colon V_0\to\prod_j\Phi_j(V_0)$. Then $\ker\Phi\subseteq\ker\Phi_0$,
so
$\operatorname{rank}\Phi_0=\dim V_0-\dim\ker\Phi_0\le\dim V_0-\dim\ker\Phi=\operatorname{rank}\Phi
\le\sum_j\operatorname{rank}\Phi_j$.
\end{proof}

\begin{proposition}[finite inequality]\label{prop:finite}
Let $S\in\Omega(n,b,m)$, let $\sigma$ be a sign sequence, let $s,B,k,r,w,u,a,t\ge0$ be integers and
let $\xi>0$ be real. Suppose that the following conditions hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The sequence $S$ is $(s,\xi)$-expanding.
\item The integers $s$ and $B$ satisfy $B+1\le\xi s/2$ and $b\le B$.
\item The integer $k$ satisfies $2w\le k$, $4k\le n$ and $k\ge1$.
\item The degree budget $(a+1)\max(k+b,\,k+u+rw)+bt\le B$ holds.
\item The weight satisfies $\Wt_{4k/n}(S,s)\le k/2$.
\end{enumerate}
If $\Core$ supports a shared refutation of $(C_i^{S,\sigma})_i$ with arity $a$, $t$ side axioms,
factor degree $w$ and coefficient degree $u$, then
\[
\frac r4\Bigl(\frac k{2n}\Bigr)^w-\Wt_{4k/n}(S,s)\le\log\bigl(2\size\Core\bigr).
\]
\end{proposition}
% Lean: finite_inequality, boundaryFamily_card_pos, degree_axioms_le, degree_sum_le (B0014/Finite.lean)

\begin{proof}
Let $\Core^*$ be the set of nonzero members of $\Core$, let $\Delta=\max(k+b,k+u+rw)$,
$\beta=(k/2n)^w$ and $\omega=\Wt_{4k/n}(S,s)$, and let $\Red=\Red_{S,\sigma,s,B}$. Condition (iv)
gives $k\le\Delta\le B$.

For $T\in\Core\subseteq\Prods w$, \cref{prop:approx}, which applies since $3k\le n$, gives a
function $\Xi_T$ with $\deg\Xi_T\le rw$ and $\Rk_k(T+\Xi_T)\le2\binom nke^{-r\beta/4}$. For
$T\in\Core^*$ let $\Phi_T\colon\Pol k\to\Fun$ be the map $f\mapsto(T+\Xi_T)f$, whose rank is
$\Rk_k(T+\Xi_T)$.

Let $f\in\Pol k$ satisfy $\Phi_T(f)=0$ for all $T\in\Core^*$. We check the hypotheses of
\cref{lem:mask} with this $\Delta$. For every $i$, $\deg(fC_i)\le k+b\le\Delta$, and
$\Red(fC_i)=0$ by \cref{lem:redideal}, as $\deg f+\deg C_i\le k+b\le B$, and \cref{lem:redaxiom}.
Let $g=\sum_{T\in\Core}H_TT\in\Span_u\Core$. If $T=0$, then $fH_TT=0$. If $T\ne0$, then
$(T+\Xi_T)f=0$ gives $fT=f\Xi_T$ pointwise in $\FF$, so
$\deg(H_TfT)=\deg(H_Tf\Xi_T)\le u+k+rw\le\Delta$. Hence $\deg(fg)\le\Delta$, and (iv) gives
$(a+1)\Delta+bt\le B$. So $\Red(f)=0$. By \cref{lem:budget} applied to the restriction of $\Red$ to
$\Pol k$ and the maps $\Phi_T$ with $T\in\Core^*$,
\[
\operatorname{rank}(\Red|_{\Pol k})\le\sum_{T\in\Core^*}\Rk_k(T+\Xi_T)\le
\size\Core\cdot2\binom nke^{-r\beta/4}.
\]
\Cref{lem:rank}, which applies by (i), (iii), (v) and $k\le B$, gives
$\operatorname{rank}(\Red|_{\Pol k})\ge\binom nke^{-\omega}$. Combining the two bounds,
$\binom nke^{-\omega}\le2\size\Core\binom nke^{-r\beta/4}$, so
$2\size\Core\ge e^{r\beta/4-\omega}>0$, and taking logarithms gives the claim.
\end{proof}

\section{Random scope sequences}\label{sec:random}

In this section $b\ge3$ and $\alpha>0$ are fixed, $m=\lfloor\alpha n\rfloor$ and $M=\max\{1,\alpha\}$,
so that $m\le Mn$. The counting definition of high probability (\cref{def:whp}) applies to all
$n$, while probabilities and expectations refer to the uniform measure on $\Omega_n=\Omega(n,b,m)$
and are computed only for $n\ge b$, where $\Omega_n$ is nonempty. The expansion arguments follow
\cite{BenSassonWigderson01,AlekhnovichRazborov03,Alekhnovich11}. We first collect elementary facts, then prove expansion and the bound on
the boundary weight, and finally choose the parameters.

\subsection{Elementary facts}

\begin{lemma}\label{lem:whpfacts}
Families of events $Z_n\subseteq\Omega_n$ have the following properties.
\begin{enumerate}[label=(W\arabic*),leftmargin=*]
\item If $Z_n$ holds with high probability and $Z_n\subseteq Z'_n$ for all large $n$, then $Z'_n$
holds with high probability.
\item If $Z_n$ and $Z'_n$ hold with high probability, then so does $Z_n\cap Z'_n$.
\item If $\Pr[\Omega_n\setminus Z_n]\le\delta_n$ for all large $n$ with $\delta_n\to0$, or if for
every $\varepsilon>0$ the bound $\Pr[\Omega_n\setminus Z_n]\le\varepsilon$ holds for all large
$n$, then $Z_n$ holds with high probability.
\end{enumerate}
\end{lemma}
% Lean: WithHighProb.mono, WithHighProb.and, withHighProb_of_bad (B0014/Counting.lean), withHighProb_of_eps (B0014/Boundaries.lean)

\begin{proof}
For (W1), keep $\varepsilon_n$ for the large $n$ at which the inclusion holds and put
$\varepsilon_n=1$ for the finitely many other $n$. For (W2), add the two sequences. For (W3), take
$\varepsilon_n=\Pr[\Omega_n\setminus Z_n]$, and $\varepsilon_n=1$ where $\Omega_n=\emptyset$. Under
either hypothesis this sequence tends to $0$.
\end{proof}

\begin{lemma}\label{lem:probfacts}
For $n\ge b$ the uniform measure on $\Omega_n$ has the following properties.
\begin{enumerate}[label=(P\arabic*),leftmargin=*]
\item Events that depend on disjoint sets of coordinates $S_i$ are independent.
\item If an event $Z$ does not depend on $S_l$ and an event $Z'$ satisfies $\Pr_{S_l}[Z']\le p_0$
for every value of the other coordinates, then $\Pr[Z\cap Z']\le p_0\Pr[Z]$.
\item For a fixed $U\subseteq[n]$, a uniformly random scope meets $U$ with probability at most
$b|U|/n$.
\item For $z\le n$, $\binom zb/\binom nb\le(z/n)^b$.
\end{enumerate}
\end{lemma}
% Lean: card_pi_indep, card_scope_meets, choose_div_choose_le (B0014/Counting.lean), card_filter_and_update_le (B0014/Trees.lean)

\begin{proof}
Parts (P1) and (P2) hold because the uniform measure on $\Omega_n$ is the product of the uniform
measures on the coordinates. For (P3), a given $v\in[n]$ lies in a uniformly random scope with
probability $1-\binom{n-1}b/\binom nb=b/n$, and we apply the union bound over $v\in U$. For (P4),
the inequality $\binom zb\,n^b\le\binom nb\,z^b$ follows by induction on $b$ from
$(z-b)n\le(n-b)z$.
\end{proof}

\subsection{Expansion}

\begin{lemma}[expansion]\label{lem:expansion}
Let $\chi=b\,(e^{b+1}Mb)^8$ and $\gamma=1/(2\chi)$. Then $\gamma b\le1$, and with high probability $S$ is
$(\lfloor\gamma n\rfloor,b-\frac94)$-expanding. For $n\ge\max\{1,b\}$ the failure probability is at
most $480\chi/n$.
\end{lemma}
% Lean: lem_expansion, chiConst, gammaConst (P0004/Constants.lean), bad_count_le (B0014/Expansion.lean)

\begin{proof}
We have $\gamma b=b/(2\chi)\le1$ as $\chi\ge b$. Let $\psi=e^{b+1}Mb\ge1$ and $s=\lfloor\gamma n\rfloor$,
so that $2\chi s\le n$ and hence $bs\le n$. For every $J\subseteq[m]$ we have
$\sum_{v\in\Var(J)}|\{i\in J:v\in S_i\}|=b|J|$, and every $v\in\Var(J)\setminus\partial J$ lies in
at least two clauses of $J$, so $2|\Var(J)|\le|\partial J|+b|J|$. If
$8b|J|\le8|\Var(J)|+9|J|$, then $|\partial J|\ge2|\Var(J)|-b|J|\ge(b-\frac94)|J|$. So if $S$ is not
expanding, there is $J$ with $1\le|J|=j\le s$ and $|\Var(J)|\le z_j$, where
$z_j=\lfloor(8bj-9j)/8\rfloor\le bj\le n$, and then all $S_i$ with $i\in J$ lie in some
$U\subseteq[n]$ with $|U|=z_j$. By the union bound and (P4),
\[
\Pr[S\text{ is not expanding}]\le\sum_{j=1}^{s}\binom mj\binom n{z_j}\Bigl(\frac{z_j}n\Bigr)^{bj}.
\]
Fix $j$ with $1\le j\le\min(s,m)$, as the terms with $j>m$ vanish. Then $2\chi j\le n$. Put
$h_j=\lfloor(j+7)/8\rfloor=\lceil j/8\rceil\ge1$. Since $z_j=bj-j-\lceil j/8\rceil$, we have
$z_j+j+h_j=bj$ and $j\le8h_j$. Now $\binom n{z_j}(z_j/n)^{z_j}\le z_j^{z_j}/z_j!\le e^{z_j}\le
e^{bj}$, further $(z_j/n)^{bj-z_j}=(z_j/n)^{j+h_j}\le(bj/n)^{j+h_j}$ as $z_j\le bj\le n$, and
$\binom mj(bj/n)^j\le\frac{(Mn)^j}{j!}\frac{(bj)^j}{n^j}\le(eMb)^j$. Hence the $j$-th term is at
most $\psi^j(bj/n)^{h_j}\le(\psi^8bj/n)^{h_j}$, as $\psi\ge1$ and $j\le8h_j$. With
$y_j=\psi^8bj/n=\chi j/n\le\frac12$,
\[
y_j^{h_j}\le y_j\bigl(\tfrac12\bigr)^{h_j-1}=2y_j\bigl(\tfrac12\bigr)^{h_j}\le2y_j\bigl(\tfrac{15}{16}
\bigr)^{j},
\]
because $\frac12\le(\frac{15}{16})^8$ and $8h_j\ge j$. Since $\sum_{j\ge1}j(\frac{15}{16})^j=240$,
the sum is at most $2\chi\cdot240/n$, and \cref{lem:whpfacts}(W3) concludes the proof.
\end{proof}

\subsection{Connected sets and the boundary weight}

\begin{definition}[connected sets and exceptional pairs]\label{def:counts}
For a scope sequence $S$ and $j\ge0$, let $\cc_j(S)$ be the number of connected $J\subseteq[m]$
with $|J|=j$, and let $\pc(S)$ be the number of $J\subseteq[m]$ with $|J|=2$ and $|\partial J|<b$.
\end{definition}
% Lean: connectedCount (B0014/Defs.lean), pairCount (B0014/Boundaries.lean)

\begin{lemma}[spanning trees]\label{lem:trees}
For $J\subseteq[m]$ with $|J|=j\ge1$,
\[
\Pr[J\text{ is connected}]\le j^{j-1}\bigl(b^2/n\bigr)^{j-1}.
\]
Consequently $\Ex\cc_j\le n\zeta^j$ for $j\ge1$, where $\zeta=eMb^2\ge1$.
\end{lemma}
% Lean: card_connected_le, exists_tree, layer_covers, card_tree_le, choose_tree_le, sum_connectedCount_le (B0014/Trees.lean)

\begin{proof}
Fix $i_0\in J$, and define layers $\mathcal D_0=\{i_0\}$ and
$\mathcal D_{h+1}=\mathcal D_h\cup\{i\in J:S_i\cap S_l\ne\emptyset\text{ for some }l\in\mathcal
D_h\}$. If $J$ is connected, every $i\in J$ lies in some layer, since otherwise the set of
clauses reached would be a proper nonempty subset of $J$ that shares no variable with its
complement. Let $\dpt(i)$ be the least index of a layer containing $i$. For $i\in J\setminus\{i_0\}$
there is $\prt(i)\in\mathcal D_{\dpt(i)-1}$ with $S_i\cap S_{\prt(i)}\ne\emptyset$, and
$\dpt(\prt(i))<\dpt(i)$. Call a map $\prt\colon J\setminus\{i_0\}\to J$ admissible if some
function $\dpt\colon J\to\mathbb N$ satisfies $\dpt(\prt(i))<\dpt(i)$ for all
$i\in J\setminus\{i_0\}$. There are at most $j^{j-1}$ such maps, and if $J$ is connected, then for
some admissible $\prt$ the set $S_i$ meets $S_{\prt(i)}$ for every $i\in J\setminus\{i_0\}$. For an
admissible $\prt$ and $D\subseteq J\setminus\{i_0\}$ we show by induction on $|D|$ that the
probability that $S_i\cap S_{\prt(i)}\ne\emptyset$ for all $i\in D$
is at most $(b^2/n)^{|D|}$. Pick $l\in D$ with $\dpt(l)$ maximal. Then $\prt(l)\ne l$, and every
$i\in D\setminus\{l\}$ satisfies $i\neq l$ and $\prt(i)\ne l$, as
$\dpt(\prt(i))<\dpt(i)\le\dpt(l)$. The event for $D\setminus\{l\}$ does not depend on $S_l$, and for
fixed other coordinates $S_l$ meets $S_{\prt(l)}$ with probability at most $b^2/n$ by (P3), so
(P2) completes the induction. This proves the first claim. Then
\[
\Ex\cc_j\le\binom mj j^{j-1}\Bigl(\frac{b^2}n\Bigr)^{j-1}\le\frac{(Mn)^j}{j!}\,j^j\,
\frac{(b^2)^j}{n^{j-1}}\le n(eMb^2)^j,
\]
using $j^j/j!\le e^j$ and $b^2\ge1$.
\end{proof}

\begin{lemma}\label{lem:Xwhp}
With high probability $\cc_j(S)\le n(2\zeta)^j$ for all $j\ge0$.
\end{lemma}
% Lean: connectedCount_whp, card_bad_le, card_large_markov, card_large_cheb, variance_le, sq_connectedCount_le, card_mul_sum_disjoint_le, connected_union, connectedCount_pos (B0014/Boundaries.lean), markov_count, chebyshev_count (B0014/Counting.lean)

\begin{proof}
If $J$ and $K$ are connected and $J\cap K\neq\emptyset$, then $J\cup K$ is connected. Indeed, let
$\emptyset\ne I\subsetneq J\cup K$. If $I\cap J$ is a nonempty proper subset of $J$, or $I\cap K$ a
nonempty proper subset of $K$, the connectivity of $J$ or of $K$ gives the required pair.
Otherwise each of $J$ and $K$ is contained in $I$ or disjoint from it, and a common element of
$J\cap K$ forces $J\cup K\subseteq I$ or $I=\emptyset$, both of which are excluded.

The square $\cc_j^2$ counts the pairs $(J,K)$ of connected $j$-sets. By (P1) the expected number of
disjoint pairs is $\sum_{J\cap K=\emptyset}\Pr[J\text{ connected}]\Pr[K\text{ connected}]\le(\Ex\cc_j)^2$.
For an intersecting pair the union $J\cup K$ is connected with $1\le|J\cup K|\le2j$, and each
connected set $U$ arises from at most $3^{|U|}\le4^{|U|}$ pairs, since each element of $U$ lies in
$J$ only, in $K$ only, or in both, so the number of intersecting pairs is at
most $\sum_{l=1}^{2j}4^l\cc_l$. Hence, by \cref{lem:trees}, for $j\ge1$
\[
\operatorname{Var}\cc_j=\Ex\cc_j^2-(\Ex\cc_j)^2\le\sum_{l=1}^{2j}4^ln\zeta^l\le2j\,n\,16^j\zeta^{2j},
\]
since $4\zeta\ge1$. If $\cc_j>n(2\zeta)^j$, then $\cc_j>0$, so $1\le j\le m$. By Markov's
inequality, $\Pr[\cc_j>n(2\zeta)^j]\le\Ex\cc_j/(n(2\zeta)^j)\le2^{-j}$. By Chebyshev's inequality,
since $n(2\zeta)^j=2^jn\zeta^j\ge\Ex\cc_j+n\zeta^j$,
\[
\Pr\bigl[\cc_j>n(2\zeta)^j\bigr]\le\Pr\bigl[|\cc_j-\Ex\cc_j|\ge n\zeta^j\bigr]\le\frac{2j\,16^j}n.
\]
Thus for every integer $j_0$,
\[
\Pr\bigl[\cc_j>n(2\zeta)^j\text{ for some }j\bigr]\le\frac1n\sum_{j=1}^{j_0}2j\,16^j
+\sum_{j>j_0}2^{-j}\le\frac1n\sum_{j=1}^{j_0}2j\,16^j+2^{-j_0}.
\]
Given $\varepsilon>0$, choose $j_0$ with $2^{-j_0}<\varepsilon/2$. The bound is then below
$\varepsilon$ for large $n$, and \cref{lem:whpfacts}(W3) concludes the proof.
\end{proof}

\begin{lemma}\label{lem:Ywhp}
With high probability $\pc(S)\le\sqrt n$.
\end{lemma}
% Lean: pairCount_whp, sum_pairCount_le, card_scopes_overlap, card_overlap_mul_le, card_superset_eq, card_boundary_pair (B0014/Boundaries.lean)

\begin{proof}
Let $i\ne l$. If $|S_i\cap S_l|\le1$, then $S_i\setminus S_l$ and $S_l\setminus S_i$ are disjoint
subsets of $\partial\{i,l\}$ of total size at least $2b-2\ge b$. So $|\partial\{i,l\}|<b$ implies
$|S_i\cap S_l|\ge2$. For fixed $S_l$, a uniformly random scope contains a given pair of elements of
$S_l$ with probability $\binom{n-2}{b-2}/\binom nb=\binom b2/\binom n2$, and by the union bound and
(P2), $\Pr[|S_i\cap S_l|\ge2]\le\binom b2^2/\binom n2$. For $n\ge2$ we have
$\binom m2\le2M^2\binom n2$, as $m(m-1)\le M^2n^2\le2M^2n(n-1)$. So $\Ex\pc\le2M^2\binom b2^2$, and
by Markov's inequality $\Pr[\pc>\sqrt n]\le2M^2\binom b2^2/\sqrt n\to0$.
\end{proof}

\begin{lemma}[deterministic weight bound]\label{lem:weight}
Let $n\ge1$, let $S\in\Omega(n,b,m)$ be $(s,b-\frac94)$-expanding, let $\Lambda\ge1$ be real with
$\cc_j(S)\le n\Lambda^j$ for all $j$ and $\pc(S)\le\sqrt n$, and let $n^{-1/2}\le q\le1$ with
$(2\Lambda)^4q^b\le1$. Then
\[
\Wt_q(S,s)\le\bigl(2(2\Lambda)^7+1\bigr)\,n\,q^b.
\]
\end{lemma}
% Lean: weight_le, geom_term_le, boundary_exponent, card_boundary_singleton, expanding_nat (B0014/Boundaries.lean)

\begin{proof}
Since $\Bfam(S,s)$ is the image of the map $J\mapsto\partial J$ on connected sets $J$ with
$|J|\le s$, we have $\Wt_q(S,s)\le\sum_Jq^{|\partial J|}$ over these $J$. Expansion gives
$4b|J|\le4|\partial J|+9|J|$ for $1\le|J|\le s$. Call $J$ \emph{exceptional} if $|J|=2$ and
$|\partial J|<b$. We claim that every connected $J$ with $|J|\le s$ that is not exceptional
satisfies $|\partial J|\ge b\max(1,\lfloor|J|/4\rfloor)$. For $|J|=1$, the boundary $\partial J$ is
a scope and has $b$ elements, and for $|J|=2$ the claim is the definition. For $j=|J|=3$ we get
$4|\partial J|\ge12b-27\ge4b-3$, so $|\partial J|\ge b$. For $j\ge4$ write $j=4\upsilon+\varrho$
with $0\le\varrho<4$. Then $4|\partial J|\ge16b\upsilon+4b\varrho-36\upsilon-9\varrho\ge4b\upsilon$
as $b\ge3$. For exceptional $J$ the inequality $8b\le4|\partial J|+18\le4(b-1)+18$ forces $b=3$, and
then $4|\partial J|\ge6$, so $|\partial J|\ge2$ and $q^{|\partial J|}\le q^2$.

Since $q\le1$, a non-exceptional $J$ has $q^{|\partial J|}\le(q^b)^{\max(1,\lfloor|J|/4\rfloor)}$,
so the non-exceptional sets contribute at most
$\sum_{j\ge0}\cc_j\,(q^b)^{\max(1,\lfloor j/4\rfloor)}\le\sum_jn\Lambda^j(q^b)^{\max(1,\lfloor
j/4\rfloor)}$. Writing $\max(1,\lfloor j/4\rfloor)=\iota+1$, we have $j\le4\iota+7$ and
\[
\Lambda^j(q^b)^{\iota+1}=(2\Lambda)^j2^{-j}(q^b)^{\iota+1}\le(2\Lambda)^{4\iota+7}(q^b)^{\iota+1}
2^{-j}=q^b(2\Lambda)^7\bigl((2\Lambda)^4q^b\bigr)^\iota2^{-j}\le q^b(2\Lambda)^72^{-j},
\]
so their contribution is at most $2(2\Lambda)^7nq^b$. Exceptional sets exist only for $b=3$, there
are at most $\pc(S)\le\sqrt n$ of them, and $\sqrt n\le nq$ because $q\sqrt n\ge1$. They contribute
at most $\sqrt nq^2\le nq^3=nq^b$.
\end{proof}

\begin{proposition}[random scopes]\label{prop:random}
Let $\gamma$ be as in \cref{lem:expansion}, $\zeta=eMb^2$, $q_0=(4\zeta)^{-4}$ and
$\nu=2(4\zeta)^7+1$, so that $\gamma>0$, $\gamma b\le1$, $0<q_0\le1$ and $\nu>0$. With high
probability $S$ is $(\lfloor\gamma n\rfloor,b-\frac94)$-expanding and
$\Wt_q(S,\lfloor\gamma n\rfloor)\le\nu nq^b$ for all $q$ with $n^{-1/2}\le q\le q_0$.
\end{proposition}
% Lean: prop_random, zetaConst, q0Const, nuConst (P0004/Constants.lean), weight_le, connectedCount_whp, pairCount_whp (B0014/Boundaries.lean)

\begin{proof}
Intersect the events of \cref{lem:expansion,lem:Xwhp,lem:Ywhp} by \cref{lem:whpfacts}(W2) and restrict to $n\ge1$ by
\cref{lem:whpfacts}(W1). For $q\le q_0\le1$ we have $q^b\le q\le q_0$, so $(4\zeta)^4q^b\le1$, and \cref{lem:weight}
with $s=\lfloor\gamma n\rfloor$ and $\Lambda=2\zeta\ge1$ gives the claim.
\end{proof}

\subsection{Choice of parameters}

\begin{lemma}\label{lem:cube}
Let $y,z\ge0$ and $\eta$ be reals with $y^3\le z$ and $1\le64\eta^6z$. Then $y^2\le4\eta^2z$.
\end{lemma}
% Lean: sq_le_of_cube_le (B0014/Main.lean)

\begin{proof}
Otherwise $(y^2)^3>(4\eta^2z)^3=64\eta^6z\cdot z^2\ge z^2\ge(y^3)^2$, a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{thm:shared}]
Take $\gamma$, $q_0$ and $\nu$ from \cref{prop:random}, and set $\mu=\gamma/(16b)$,
$\eta=\mu q_0/(64(\nu+1)8^{b-1})$ and $c=\mu(\eta/4)^{b-1}/16$. Then $\mu\le1$ and $\eta\le\mu$.
Further $16\eta\le\gamma$, as $\mu\le\gamma/48$, and $4\eta\le q_0$, as
$4\mu\le64(\nu+1)8^{b-1}$. Moreover
\begin{equation}\label{eq:nu}
4\nu\eta\cdot16\cdot8^{b-1}=\mu\,\frac{\nu q_0}{\nu+1}\le\mu.
\end{equation}
Let $Z_n$ be the event of \cref{prop:random}. By \cref{lem:whpfacts}(W1) it suffices to prove the conclusion for every
$S\in Z_n$ and every $n$ with
\begin{equation}\label{eq:nlarge}
1024b^2\le\gamma^2n,\qquad4\le\mu^2n,\qquad16b^2\le\eta^2n,\qquad1\le64\eta^6n.
\end{equation}
Fix such $n$ and $S$, a sign sequence $\sigma$, an integer $a\ge2$ with $a^b\le n$, and a core
$\Core$ that supports a shared refutation with arity $a$, $\lfloor\mu n\rfloor$ side axioms,
factor degree $b-1$ and coefficient degree $\lfloor\mu n/a\rfloor$. Since $b\ge3$, we have
$a^2\le a^3\le n$, so $n>0$, and \eqref{eq:nlarge} gives
\begin{equation}\label{eq:arity}
32ab\le\gamma n,\qquad4ab\le\eta n,\qquad2a\le\mu n,\qquad a^2\le4\eta^2n.
\end{equation}
The first three follow by squaring, for instance $(32ab)^2\le1024b^2n\le(\gamma n)^2$, and the last
follows from \cref{lem:cube} with $y=a$ and $z=n$. Put
\[
s=\lfloor\gamma n\rfloor,\quad k=\lfloor\eta n/a\rfloor,\quad r=\lfloor\mu n/a\rfloor,\quad
t=\lfloor\mu n\rfloor,\quad B=\lfloor3s/8\rfloor-1,\quad w=b-1,\quad u=r.
\]

We first check the ranges of the integer parameters. By \eqref{eq:arity}, $\eta n/a\ge4b\ge2$ and
$\mu n/a\ge2$, hence $\frac{\eta n}{2a}\le k\le\frac{\eta n}a$ and
$\frac{\mu n}{2a}\le r\le\frac{\mu n}a$. Also $t\le\mu n$. Since $k>\eta n/a-1\ge4b-1$, we have
$k\ge1$ and $2(b-1)\le k$, and $4k\le2\eta n\le n$ as $\eta\le1/48$. Further
$s>\gamma n-1\ge32ab-1\ge191$, so $\lfloor3s/8\rfloor\ge1$, $8(B+1)\le3s\le8B+15$, and
$B+1\le\frac38s\le(b-\frac94)\frac s2$.

Next we check the degree budget. We have $k+u+rw=k+rb$ and $\max(k+b,k+rb)\le k+rb+b$. Using
$(a+1)/a\le3/2$, $b\mu=\gamma/16$ and $\eta\le\gamma/16$, we get
$(a+1)(k+rb)\le\frac32(\eta+b\mu)n\le\frac{3\gamma n}{16}$, further
$(a+1)b\le\frac32ab\le\frac{3\gamma n}{64}$ and $bt\le b\mu n=\frac{\gamma n}{16}$. Hence
$(a+1)\max(k+b,k+u+rw)+bt\le\frac{19}{64}\gamma n$. As $8B\ge3s-15>3\gamma n-18$ and
$\gamma n\ge192$, we obtain $\frac{19}{64}\gamma n\le\frac{3\gamma n-18}8<B$. Also
$b\le(a+1)(k+rb+b)\le B$.

Next we bound the weight. Let $q=4k/n$. Then $\frac{2\eta}a\le q\le\frac{4\eta}a\le2\eta$, so
$q\le q_0$ and $q\le1$. By \eqref{eq:arity}, $a\le2\eta\sqrt n$, so $n^{-1/2}\le2\eta/a\le q$.
Since $S\in Z_n$, we have $\Wt_q(S,s)\le\nu nq^b$. By \eqref{eq:nu} and $qa\le4\eta$,
$\nu qa\cdot16\cdot8^{b-1}\le\mu$, so
\begin{equation}\label{eq:spare}
\nu q\le\frac{\mu}{16a8^{b-1}}\le\frac1{32}.
\end{equation}
Since $q^{b-1}\le q$, this gives $\Wt_q(S,s)\le\nu q\cdot nq^{b-1}\le\frac1{32}nq=\frac k8\le
\frac k2$.

Finally, \cref{prop:finite} applies with $\xi=b-\frac94>0$ and gives, with $k/(2n)=q/8$,
\[
\frac r4\Bigl(\frac q8\Bigr)^{b-1}-\Wt_q(S,s)\le\log\bigl(2\size\Core\bigr).
\]
Let $\varpi=\mu nq^{b-1}/(16a8^{b-1})$. By \eqref{eq:spare},
$\Wt_q(S,s)\le\nu q\,nq^{b-1}\le\varpi$. Since $r/4\ge\mu n/(8a)$, we have
$2\varpi\le\frac r4(q/8)^{b-1}$. Since $q\ge2\eta/a=8(\eta/4)/a$, we have
$\varpi\ge\mu n(\eta/4)^{b-1}/(16a^b)=cn/a^b$. Therefore
$cn/a^b\le\varpi\le2\varpi-\Wt_q(S,s)\le\log(2\size\Core)$.
\end{proof}

\begin{lemma}\label{lem:monotone}
If $\Core$ supports a binary scalar refutation with factor degree $d$, then for all integers
$a\ge2$, $t\ge0$ and $u\ge0$ it supports a shared refutation with arity $a$, $t$ side axioms,
factor degree $d$ and coefficient degree $u$.
\end{lemma}
% Lean: BinaryScalarRefutation.toShared, refutes_mono, scalarSpan_coefficientSpan (B0014/Monotone.lean)

\begin{proof}
We have $\Span\Core\subseteq\Span_u\Core$, because constant coefficients have degree $0$, and a rule
with $|P|\le2$ and $Q=\emptyset$ is admissible under the bounds $a\ge2$ and $t\ge0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:lower}]
Take $\mu$ and $c$ from \cref{thm:shared} and put $c'=c/2^{b+1}$. By \cref{lem:whpfacts}(W1) it suffices to treat $n$
with $n\ge2^b$ and $c'n\ge1$ and scope sequences $S$ in the event of \cref{thm:shared}. Let $\Core$
support a binary scalar refutation with factor degree $b-1$. By \cref{lem:monotone} it supports a
shared refutation with arity $2$, which is admissible since $2^b\le n$, with $\lfloor\mu n\rfloor$
side axioms and coefficient degree $\lfloor\mu n/2\rfloor$. With $y=c'n$, \cref{thm:shared} gives
$2y=cn/2^b\le\log(2\size\Core)$. As $y\ge1$, we have $2\size\Core\ge e^{2y}$, and
$e^y\ge1+y\ge2$ gives $2\size\Core\ge e^y\cdot e^y\ge2e^y$, that is, $\size\Core\ge e^{c'n}$. With
the value of $c$ from \cref{thm:shared}, $c'=\mu(\eta/4)^{b-1}/2^{b+5}$.
\end{proof}

The constants of \cref{thm:lower,thm:shared} are explicit but very small.

\begin{proposition}[size of the constants]\label{prop:constants}
Let $\chi$ and $\gamma$ be as in \cref{lem:expansion}. Then $\gamma=1/(2\chi)\le e^{-8b}$. For
$n\ge\max\{1,b\}$ the probability that $S$ is not $(\lfloor\gamma n\rfloor,b-\frac94)$-expanding is
at most $480\chi/n$, and for $n\ge2$ the probability that $\pc(S)>\sqrt n$ is at most
$2M^2\binom b2^2/\sqrt n$.
\end{proposition}
% Lean: prop_constants (P0004/Constants.lean)

\begin{proof}
Since $eMb\ge1$, we have $\chi\ge(e^b)^8=e^{8b}$, so $\gamma\le e^{-8b}$. The two bounds on
probabilities are shown in the proofs of \cref{lem:expansion,lem:Ywhp}.
\end{proof}

The dependence $n/a^b$ comes from $k$ and $r$ being of order $n/a$, which the degree budget
$(a+1)\Delta\le B$ forces, and the factor $\frac12$ comes from $\Nle nk\le2\binom nk$.

With the values of $\mu$ and $c$ given in \cref{thm:shared}, the hypothesis $a^b\le n$ can be
dropped.

\begin{proposition}[arbitrary arity]\label{prop:arity}
Let $\mu$ and $c$ be the values given in \cref{thm:shared}.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Let $b\ge1$, $S\in\Omega(n,b,m)$, $\sigma$ a sign sequence and $a,t,u\ge0$. Every finite
$\Core\subseteq\Fun$ for which an $(a,t,\Span_u\Core)$-refutation of $(C_i^{S,\sigma})_i$ exists has
a nonzero member.
\item We have $c\le1/16<\log2$, and with high probability over
$S\in\Omega(n,b,\lfloor\alpha n\rfloor)$, for every $\sigma$, every integer $a\ge2$ and every finite
$\Core\subseteq\Fun$ that supports a shared refutation of $(C_i^{S,\sigma})_i$ with arity $a$,
$\lfloor\mu n\rfloor$ side axioms, factor degree $b-1$ and coefficient degree
$\lfloor\mu n/a\rfloor$, we have $\size\Core\ge1$ and $cn/a^b\le\log(2\size\Core)$.
\end{enumerate}
\end{proposition}
% Lean: productCount_pos_of_refutes, prop_arity (P0004/Theorems.lean)

\begin{proof}
For (i), the last line $1$ is not a clause axiom, because $C_i=1$ would need $S_i=\emptyset$, and
hence lies in $\Span_u\Core$, so some member of $\Core$ is nonzero. For (ii), $c\le1/16$ follows
from $\mu\le1$ and $\eta\le4$, and $1/16<1/2\le\log2$. If $a^b\le n$, \cref{thm:shared} applies.
For $a^b>n$, part (i) gives $\log(2\size\Core)\ge\log2$, and $cn/a^b<c<\log2\le\log(2\size\Core)$.
\end{proof}

The proof of \cref{thm:shared} uses $a^b\le n$ only through $a^2\le a^3\le n$, which gives
\eqref{eq:arity}, and in particular $a\le2\eta\sqrt n$, so that $q=4k/n\ge n^{-1/2}$ lies in the
range of \cref{prop:random}.

\section{Upper bounds and unsatisfiability}\label{sec:upper}

\subsection{Refutations with few products}

The balanced-tree construction of Alekseev et al.\
\cite[Proposition~6.15 and Corollary~6.16]{AGIPRT26} also gives \cref{thm:upper} when clause axiom
lines are free (\cref{sec:intro}). The chain below is a second implementation.
% Lean: balanced_tree_core, upper_balanced_tree (P0004/BalancedTree.lean)

\begin{proof}[Proof of \cref{thm:upper}]
Write $C_i=C_i^{S,\sigma}$. Unsatisfiability forces $m\ge1$. For $0\le j<m$ let
$\Pi_j=\prod_{i\le j}(1+C_i)$, and let $\Core=\{1\}\cup\{\Pi_j:j<m\}$. Each factor $1+C_i$ has
degree at most $b$ by \cref{lem:anf}(iii) and~(iv), and $1$ is the empty product, so
$\Core\subseteq\Prods b$. Since every $x$ has some $C_i(x)=1$, some factor $1+C_i(x)$ vanishes, and
$\Pi_{m-1}=0$. Hence the nonzero members of $\Core$ lie in $\{1\}\cup\{\Pi_j:j<m-1\}$, and
$\size\Core\le m$.

The refutation consists of the clause axiom lines $C_0,\dots,C_{m-1}$, followed by the lines $1+\Pi_j$ for $j=0,\dots,m-1$. Each of these lies in
$\Span\Core$. The line $1+\Pi_0=1+(1+C_0)$ vanishes wherever $C_0$ vanishes, so it follows from one
premise. For $0\le j<m-1$, if $(1+\Pi_j)(x)=0$ and $C_{j+1}(x)=0$, then $\Pi_j(x)=1$ and
$\Pi_{j+1}(x)=\Pi_j(x)(1+0)=1$, so $(1+\Pi_{j+1})(x)=0$, and $1+\Pi_{j+1}$ follows from two earlier lines
with $Q=\emptyset$. The last line is $1+\Pi_{m-1}=1$.
\end{proof}

Factor degree $1$ suffices for every unsatisfiable system, at the cost of exponentially many
products.

\begin{proposition}[completeness at factor degree $1$]\label{prop:complete}
For all $n,b,m\ge0$, every $S\in\Omega(n,b,m)$ and every sign sequence $\sigma$, if
$(C_i^{S,\sigma})_i$ is unsatisfiable, then some finite $\Core\subseteq\Fun$ supports a binary
scalar refutation of $(C_i^{S,\sigma})_i$ with factor degree $1$ and $\size\Core\le2^n$.
\end{proposition}
% Lean: LinearFactorsComplete (B0014/Statements/Main.lean:63), LinearFactorsComplete_holds (B0014/Verify.lean:42), linearFactorsComplete, refutes_points, refutes_chain, pointInd, isProduct_pointInd, scalarSpan_pointInd (B0014/Completeness.lean), prop_complete (P0004/Theorems.lean)

\begin{proof}
For $\rho\in\Cube$ let $\mathbf e_\rho\in\Fun$ be the indicator of the point $\rho$. It is the product
of the $n$ functions $x\mapsto[x_i=\rho_i]$, each of degree at most $1$ by \cref{lem:anf}(iv), so
$\mathbf e_\rho\in\Prods1$. Let $\Core=\{\mathbf e_\rho:\rho\in\Cube\}$, so that $\size\Core\le2^n$.
Every $f\in\Fun$ equals $\sum_\rho f(\rho)\mathbf e_\rho$ and lies in $\Span\Core$. Enumerate the
points as $\rho_0,\dots,\rho_{2^n-1}$, and let $\mathbf e_{\le j}$ be the indicator of
$\{\rho_0,\dots,\rho_j\}$. The refutation consists of the clause axiom lines $C_0,\dots,C_{m-1}$,
followed by the lines $\mathbf e_{\rho_0},\dots,\mathbf e_{\rho_{2^n-1}}$, followed by the lines
$\mathbf e_{\le 0},\dots,\mathbf e_{\le 2^n-1}$. For each $j$ choose $i$ with $C_i(\rho_j)\ne0$. If $C_i(x)=0$, then
$x\ne\rho_j$ and $\mathbf e_{\rho_j}(x)=0$, so $\mathbf e_{\rho_j}$ follows from one premise. The line
$\mathbf e_{\le 0}=\mathbf e_{\rho_0}$ follows from $\mathbf e_{\rho_0}$. If $\mathbf e_{\le j}(x)=0$ and $\mathbf e_{\rho_{j+1}}(x)=0$,
then $x\notin\{\rho_0,\dots,\rho_{j+1}\}$, so $\mathbf e_{\le j+1}(x)=0$. The last line is $\mathbf e_{\le 2^n-1}=1$.
\end{proof}

\subsection{Unsatisfiability and the dichotomy}

\begin{proof}[Proof of \cref{prop:unsat}]
Let $n\ge b$, put $m=\lfloor\alpha n\rfloor$ and $\bar q=1-2^{-b}$, and fix $x\in\Cube$. For every
scope $S_i$, exactly a fraction $2^{-b}$ of the points $\sigma_i\in\Cube$ agree with $x$ on $S_i$,
so $C_i^{S,\sigma}(x)=0$ with probability $\bar q$, independently for $i\in[m]$. Hence $x$
satisfies all clauses with probability $\bar q^m$, and by the union bound over the $2^n$ points
the system is satisfiable with probability at most
\[
2^n\bar q^m=\exp(n\log2+m\log\bar q)\le\exp(-\log\bar q)\exp(\varkappa n),
\]
where $\varkappa=\log2+\alpha\log\bar q$ and we used $m>\alpha n-1$ and $\log\bar q<0$. The
hypothesis $\alpha>\alpha_b=\log2/(-\log\bar q)$ gives $\varkappa<0$, so the bound tends to $0$,
and the argument of \cref{lem:whpfacts}(W3) concludes the proof.
\end{proof}

\begin{proof}[Proof of \cref{cor:dichotomy}]
Let $c$ be as in \cref{thm:lower}, let $m=\lfloor\alpha n\rfloor$, let $\Omega'_n$ be the set of $S\in\Omega_n$ for which some sign sequence
makes the system unsatisfiable, and let $\Sigma_n=(\Cube)^m$, a set with $2^{nm}\ge1$ elements. By
\cref{prop:unsat} there are reals $\varepsilon_n\to0$ such that at least
$(1-\varepsilon_n)|\Omega_n||\Sigma_n|$ pairs $(S,\sigma)$ give an unsatisfiable system. Only
scope sequences in $\Omega'_n$ occur in these pairs, each with at most $|\Sigma_n|$ sign sequences, so
$|\Omega'_n||\Sigma_n|\ge(1-\varepsilon_n)|\Omega_n||\Sigma_n|$, and $\Omega'_n$ holds with high probability.
By \cref{lem:whpfacts}(W2) the intersection of $\Omega'_n$ with the event of \cref{thm:lower} holds with high probability.
For $S$ in the intersection and every $\sigma$ that makes the system unsatisfiable, property (b)
is \cref{thm:lower} and property (a) is \cref{thm:upper} with $m=\lfloor\alpha n\rfloor$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=\arabic*.]
\item The results locate the threshold over $\FF$. Over a field $\mathbb{F}_p$ with $p$ an odd
prime, for which bottom degrees $w\le b-1$ does semantic $\SPSP w$-PC need exponentially many
products to refute random $b$-CNFs?
\item Do semantic refutations of random $b$-CNFs whose lines are single products of polynomials of
degree $d\ge b$, such as semantic resolution over polynomials of degree $d$, need exponential size?
Pang proves this for the syntactic systems over every prime field \cite[Theorem~7.2(a)]{Pang26},
and the refutation of \cref{thm:upper} uses sums of two products.
\item The proof of \cref{thm:lower} uses random scopes only through expansion and the bound on the
boundary weight of \cref{prop:random}. For which other constant-width formula families does semantic
$\SPSP w$-PC need exponentially many products exactly for $w$ below the width of the axioms?
\item The bound of \cref{thm:shared} decays like $e^{cn/a^b}$ in the arity $a$. What is the
dependence on the arity of the least number of products?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@techreport{AGIPRT26,
  author      = {Alekseev, Yaroslav and Gryaznov, Svyatoslav and Itsykson, Dmitry and Pitassi, Toniann and Robere, Robert and Tzameret, Iddo},
  title       = {Hard Instances for Strong Semantic Proof Systems: {CNFs} for Depth-Four {PC} and Deep Instances for {AC$^0[2]$}-{Frege}},
  institution = {Electronic Colloquium on Computational Complexity},
  type        = {Technical Report},
  number      = {TR26-316},
  year        = {2026},
  url         = {https://eccc.weizmann.ac.il/report/2026/316/}
}

@misc{Pang26,
  author        = {Pang, Shuo},
  title         = {A Degree--Size Relation for Resolution over Polynomials},
  year          = {2026},
  eprint        = {2610.00837},
  version       = {2},
  archivePrefix = {arXiv},
  primaryClass  = {cs.CC}
}

@misc{Braun26,
  author        = {Braun, Kamil},
  title         = {An exponential lower bound for the bit pigeonhole principle in resolution over parities},
  year          = {2026},
  eprint        = {2609.23015},
  archivePrefix = {arXiv},
  primaryClass  = {cs.CC}
}

@article{RazTzameret08apal,
  author  = {Raz, Ran and Tzameret, Iddo},
  title   = {Resolution over linear equations and multilinear proofs},
  journal = {Annals of Pure and Applied Logic},
  volume  = {155},
  number  = {3},
  pages   = {194--224},
  year    = {2008},
  doi     = {10.1016/j.apal.2008.04.001}
}

@article{ItsyksonSokolov20,
  author  = {Itsykson, Dmitry and Sokolov, Dmitry},
  title   = {Resolution over linear equations modulo two},
  journal = {Annals of Pure and Applied Logic},
  volume  = {171},
  number  = {1},
  pages   = {102722},
  year    = {2020},
  doi     = {10.1016/j.apal.2019.102722}
}

@article{Krajicek18,
  author  = {Kraj{\'i}{\v{c}}ek, Jan},
  title   = {Randomized feasible interpolation and monotone circuits with a local oracle},
  journal = {Journal of Mathematical Logic},
  volume  = {18},
  number  = {2},
  pages   = {1850012},
  year    = {2018},
  doi     = {10.1142/S0219061318500125}
}

@article{Khaniki22,
  author  = {Khaniki, Erfan},
  title   = {On Proof Complexity of Resolution over Polynomial Calculus},
  journal = {ACM Transactions on Computational Logic},
  volume  = {23},
  number  = {3},
  pages   = {16:1--16:24},
  year    = {2022},
  doi     = {10.1145/3506702}
}

@inproceedings{CleggEdmondsImpagliazzo96,
  author    = {Clegg, Matthew and Edmonds, Jeff and Impagliazzo, Russell},
  title     = {Using the {Groebner} Basis Algorithm to Find Proofs of Unsatisfiability},
  booktitle = {Proceedings of the 28th Annual ACM Symposium on Theory of Computing (STOC 1996)},
  pages     = {174--183},
  publisher = {ACM},
  year      = {1996},
  doi       = {10.1145/237814.237860}
}

@article{BIKPRS96,
  author  = {Buss, Samuel R. and Impagliazzo, Russell and Kraj{\'i}{\v{c}}ek, Jan and Pudl{\'a}k, Pavel and Razborov, Alexander A. and Sgall, Ji{\v{r}}{\'i}},
  title   = {Proof complexity in algebraic systems and bounded depth {Frege} systems with modular counting},
  journal = {Computational Complexity},
  volume  = {6},
  number  = {3},
  pages   = {256--298},
  year    = {1996},
  doi     = {10.1007/BF01294258}
}

@article{Razborov98,
  author  = {Razborov, Alexander A.},
  title   = {Lower bounds for the polynomial calculus},
  journal = {Computational Complexity},
  volume  = {7},
  number  = {4},
  pages   = {291--324},
  year    = {1998},
  doi     = {10.1007/s000370050013}
}

@article{AlekhnovichRazborov03,
  author  = {Alekhnovich, Michael and Razborov, Alexander A.},
  title   = {Lower Bounds for Polynomial Calculus: Nonbinomial Case},
  journal = {Proceedings of the Steklov Institute of Mathematics},
  volume  = {242},
  pages   = {18--35},
  year    = {2003},
  url     = {https://www.mathnet.ru/eng/tm403}
}

@article{MiksaNordstrom24,
  author  = {Mik{\v{s}}a, Mladen and Nordstr{\"o}m, Jakob},
  title   = {A Generalized Method for Proving Polynomial Calculus Degree Lower Bounds},
  journal = {Journal of the ACM},
  volume  = {71},
  number  = {6},
  pages   = {37:1--37:43},
  year    = {2024},
  doi     = {10.1145/3675668}
}

@article{Razborov87,
  author  = {Razborov, Alexander A.},
  title   = {Lower bounds on the size of bounded depth circuits over a complete basis with logical addition},
  journal = {Mathematical Notes of the Academy of Sciences of the USSR},
  volume  = {41},
  number  = {4},
  pages   = {333--338},
  year    = {1987},
  doi     = {10.1007/BF01137685}
}

@inproceedings{Smolensky87,
  author    = {Smolensky, Roman},
  title     = {Algebraic Methods in the Theory of Lower Bounds for {Boolean} Circuit Complexity},
  booktitle = {Proceedings of the 19th Annual ACM Symposium on Theory of Computing (STOC 1987)},
  pages     = {77--82},
  publisher = {ACM},
  year      = {1987},
  doi       = {10.1145/28395.28404}
}

@article{BussKolodziejczykZdanowski15,
  author  = {Buss, Samuel R. and Ko{\l}odziejczyk, Leszek Aleksander and Zdanowski, Konrad},
  title   = {Collapsing modular counting in bounded arithmetic and constant depth propositional proofs},
  journal = {Transactions of the American Mathematical Society},
  volume  = {367},
  number  = {11},
  pages   = {7517--7563},
  year    = {2015},
  doi     = {10.1090/S0002-9947-2015-06233-3}
}

@article{BenSassonWigderson01,
  author  = {Ben-Sasson, Eli and Wigderson, Avi},
  title   = {Short proofs are narrow---resolution made simple},
  journal = {Journal of the ACM},
  volume  = {48},
  number  = {2},
  pages   = {149--169},
  year    = {2001},
  doi     = {10.1145/375827.375835}
}

@article{ChvatalSzemeredi88,
  author  = {Chv{\'a}tal, Va{\v{s}}ek and Szemer{\'e}di, Endre},
  title   = {Many hard examples for resolution},
  journal = {Journal of the ACM},
  volume  = {35},
  number  = {4},
  pages   = {759--768},
  year    = {1988},
  doi     = {10.1145/48014.48016}
}

@article{BenSassonImpagliazzo10,
  author  = {Ben-Sasson, Eli and Impagliazzo, Russell},
  title   = {Random {CNF}'s are Hard for the Polynomial Calculus},
  journal = {Computational Complexity},
  volume  = {19},
  number  = {4},
  pages   = {501--519},
  year    = {2010},
  doi     = {10.1007/s00037-010-0293-1}
}

@article{EfremenkoGarlikItsykson25,
  author  = {Efremenko, Klim and Garl{\'i}k, Michal and Itsykson, Dmitry},
  title   = {Lower Bounds for Regular Resolution over Parities},
  journal = {SIAM Journal on Computing},
  volume  = {54},
  number  = {4},
  pages   = {887--915},
  year    = {2025},
  doi     = {10.1137/24M1696640}
}

@inproceedings{BhattacharyaChattopadhyayDvorak24,
  author    = {Bhattacharya, Sreejata Kishor and Chattopadhyay, Arkadev and Dvo{\v{r}}{\'a}k, Pavel},
  title     = {Exponential Separation Between Powers of Regular and General Resolution over Parities},
  booktitle = {39th Computational Complexity Conference (CCC 2024)},
  series    = {LIPIcs},
  volume    = {300},
  pages     = {23:1--23:32},
  year      = {2024},
  doi       = {10.4230/LIPIcs.CCC.2024.23}
}

@inproceedings{AlekseevItsykson25,
  author    = {Alekseev, Yaroslav and Itsykson, Dmitry},
  title     = {Lifting to Bounded-Depth and Regular Resolutions over Parities via Games},
  booktitle = {Proceedings of the 57th Annual ACM Symposium on Theory of Computing (STOC 2025)},
  pages     = {584--595},
  publisher = {ACM},
  year      = {2025},
  doi       = {10.1145/3717823.3718150}
}

@inproceedings{EfremenkoItsykson25,
  author    = {Efremenko, Klim and Itsykson, Dmitry},
  title     = {Amortized Closure and Its Applications in Lifting for Resolution over Parities},
  booktitle = {40th Computational Complexity Conference (CCC 2025)},
  series    = {LIPIcs},
  volume    = {339},
  pages     = {8:1--8:24},
  year      = {2025},
  doi       = {10.4230/LIPIcs.CCC.2025.8}
}

@inproceedings{BBCI26,
  author    = {Bhattacharya, Sreejata Kishor and Byramji, Farzan and Chattopadhyay, Arkadev and Impagliazzo, Russell},
  title     = {Lower Bounds for Near-Quadratic-Depth Resolution over Parities},
  booktitle = {Proceedings of the 58th Annual ACM Symposium on Theory of Computing (STOC 2026)},
  pages     = {955--966},
  publisher = {ACM},
  year      = {2026},
  doi       = {10.1145/3798129.3800809}
}

@inproceedings{ItsyksonPodolskiiShekhovtsov26,
  author    = {Itsykson, Dmitry and Podolskii, Vladimir and Shekhovtsov, Alexander},
  title     = {Resolution Width Lifts to Near-Quadratic-Depth {Res($\oplus$)} Size},
  booktitle = {41st Computational Complexity Conference (CCC 2026)},
  series    = {LIPIcs},
  volume    = {383},
  pages     = {13:1--13:27},
  year      = {2026},
  doi       = {10.4230/LIPIcs.CCC.2026.13}
}

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, commit cada2849},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{li2026math,
  author    = {Yifeng Li},
  title     = {{yifen9/math}},
  howpublished = {GitHub repository},
  year      = {2026},
  url       = {https://github.com/yifen9/math}
}

@misc{Conneryd26,
  author        = {Conneryd, Jonas},
  title         = {Random ($\log n$)-{CNF} Formulas Are Hard for Depth-2 {Frege} with Modular Gates},
  year          = {2026},
  eprint        = {2610.40397},
  archivePrefix = {arXiv},
  primaryClass  = {cs.CC}
}

@article{Harris60,
  author  = {Harris, T. E.},
  title   = {A lower bound for the critical probability in a certain percolation process},
  journal = {Proceedings of the Cambridge Philosophical Society},
  volume  = {56},
  pages   = {13--20},
  year    = {1960},
  doi     = {10.1017/S0305004100034241}
}

@article{Kleitman66,
  author  = {Kleitman, D. J.},
  title   = {Families of non-disjoint subsets},
  journal = {Journal of Combinatorial Theory},
  volume  = {1},
  pages   = {153--155},
  year    = {1966},
  doi     = {10.1016/S0021-9800(66)80012-1}
}

@article{FrancoPaull83,
  author  = {Franco, John and Paull, Marvin},
  title   = {Probabilistic analysis of the {Davis} {Putnam} procedure for solving the satisfiability problem},
  journal = {Discrete Applied Mathematics},
  volume  = {5},
  pages   = {77--87},
  year    = {1983},
  doi     = {10.1016/0166-218X(83)90017-3}
}

@article{Alekhnovich11,
  author  = {Alekhnovich, Michael},
  title   = {Lower Bounds for $k$-{DNF} Resolution on Random 3-{CNFs}},
  journal = {Computational Complexity},
  volume  = {20},
  number  = {4},
  pages   = {597--614},
  year    = {2011},
  doi     = {10.1007/s00037-011-0026-0}
}

@article{BMSW13,
  author  = {Balogh, J{\'o}zsef and Morris, Robert and Samotij, Wojciech and Warnke, Lutz},
  title   = {The typical structure of sparse {$K_{r+1}$}-free graphs},
  journal = {Transactions of the American Mathematical Society},
  volume  = {368},
  number  = {9},
  pages   = {6439--6485},
  year    = {2016},
  doi     = {10.1090/tran/6552},
  eprint  = {1307.5967},
  eprinttype = {arxiv}
}

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations that state the numbered result, and the files that contain them.
A path such as \texttt{B0014/Main.lean} denotes the file \texttt{batches/B0014/B0014/Main.lean} of
\cite{clarelab2026math} at commit \texttt{cada2849}, a path such as \texttt{P0004/Theorems.lean}
denotes the file \texttt{papers/P0004/lean/P0004/Theorems.lean} of \cite{li2026math}, and the
names omit their namespace prefixes.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:lower}] \path{FixedWidthSeparation}, \path{R0045}, \path{fixedWidthSeparation}, \path{thm_lower}, \path{thm_lower_explicit}, \path{cLower}, in \path{B0014/Statements/Main.lean}, \path{B0014/Verify.lean}, \path{B0014/Main.lean}, \path{P0004/Theorems.lean}, \path{P0004/Constants.lean}
\item[\cref{prop:pr}] \path{prop_pr}, \path{SemanticSPSPRefutation}, \path{lineEval}, \path{pr}, \path{exists_binaryScalarRefutation_of_semanticSPSP}, \path{exists_semanticSPSP_of_unsatisfiable}, \path{degree_evalHom_le}, in \path{P0004/ProofSystems.lean}
\item[\cref{cor:pr}] \path{pr_lower}, in \path{P0004/ProofSystems.lean}
\item[\cref{thm:upper}] \path{WidthFactorsShort}, \path{WidthFactorsShort_holds}, \path{widthFactorsShort}, \path{thm_upper}, in \path{B0014/Statements/Main.lean}, \path{B0014/Verify.lean}, \path{B0014/Completeness.lean}, \path{P0004/Theorems.lean}
\item[\cref{prop:unsat}] \path{RandomUnsatisfiable}, \path{RandomUnsatisfiable_holds}, \path{randomUnsatisfiable}, \path{prop_unsat}, in \path{B0014/Statements/Main.lean}, \path{B0014/Verify.lean}, \path{B0014/Completeness.lean}, \path{P0004/Theorems.lean}
\item[\cref{cor:dichotomy}] \path{cor_dichotomy}, \path{whp_exists}, in \path{P0004/Theorems.lean}
\item[\cref{thm:shared}] \path{SharedProductsBound}, \path{R0046}, \path{sharedProductsBound}, \path{thm_shared}, \path{thm_shared_exp_form}, \path{thm_shared_explicit}, \path{chiConst}, \path{gammaConst}, \path{zetaConst}, \path{q0Const}, \path{nuConst}, \path{muConst}, \path{etaConst}, \path{cShared}, in \path{B0014/Statements/Main.lean}, \path{B0014/Verify.lean}, \path{B0014/Main.lean}, \path{P0004/Theorems.lean}, \path{P0004/Constants.lean}
\item[\cref{prop:respc}] \path{exists_binaryScalarRefutation_of_semanticResPC}, \path{resPC_lower}, \path{SemanticResPCRefutation}, \path{resLineFun}, \path{resLineFun_eq_zero_iff}, in \path{P0004/ProofSystems.lean}
\item[\cref{def:functions}] \path{anfCoeff}, \path{degree}, \path{pointOf}, \path{mono}, \path{degLE}, \path{binomSum}, \path{restrictRank}, in \path{B0014/Statements/Basic.lean}, \path{B0014/Defs.lean}
\item[\cref{lem:anf}] \path{anfCoeff_mono}, \path{eq_sum_anfCoeff}, \path{ext_anfCoeff}, \path{linearIndependent_mono}, \path{degree_add_le}, \path{degree_mul_le}, \path{degree_const}, \path{degree_mono}, \path{anfCoeff_add}, \path{anfCoeff_smul}, \path{anfCoeff_subset_of_depends}, \path{degree_le_of_depends}, \path{mem_degLE}, \path{finrank_degLE}, in \path{B0014/Anf.lean}
\item[\cref{def:products}] \path{IsProduct}, in \path{B0014/Statements/Basic.lean}
\item[\cref{def:cnf}] \path{Scopes}, \path{Signing}, \path{clauseAxiom}, \path{axioms}, \path{Unsatisfiable}, \path{Sat}, in \path{B0014/Statements/Basic.lean}, \path{B0014/Defs.lean}
\item[\cref{def:refutation}] \path{Refutes}, \path{ScalarSpan}, \path{CoefficientSpan}, \path{BinaryScalarRefutation}, \path{SharedRefutation}, \path{productCount}, in \path{B0014/Statements/Basic.lean}
\item[\cref{lem:degmono}] \path{lem_degmono}, in \path{P0004/Theorems.lean}
\item[\cref{prop:depth4}] \path{prop_depth4}, \path{evalHom}, \path{IsMultilinear}, \path{anfPoly}, \path{polyOf}, \path{indic}, in \path{P0004/Multilinear.lean}
\item[\cref{def:whp}] \path{WithHighProb}, \path{clauseCount}, in \path{B0014/Statements/Main.lean}
\item[\cref{def:boundary}] \path{vars}, \path{boundary}, \path{Connected}, \path{Expanding}, \path{boundaryFamily}, \path{boundaryClosure}, \path{weight}, in \path{B0014/Defs.lean}, \path{B0014/Deletion.lean}
\item[\cref{def:retained}] \path{monoKey}, \path{retained}, \path{RetainedOn}, in \path{B0014/Defs.lean}
\item[\cref{lem:key}] \path{monoKey_injective}, \path{monoKey_lt_of_card_lt}, \path{monoKey_insert_lt}, \path{monoKey_le_of_subset}, in \path{B0014/NormalForm.lean}, \path{B0014/Reduction.lean}
\item[\cref{lem:retained}] \path{linearIndependent_retained}, \path{mem_span_retained}, \path{retainedOn_univ}, \path{retainedOn_of_insert}, \path{retainedOn_of_subset}, in \path{B0014/NormalForm.lean}, \path{B0014/Downset.lean}
\item[\cref{lem:nf}] \path{exists_normal}, \path{eq_of_retained}, \path{normalOn_spec}, \path{normalOn_unique}, \path{normalOn_add}, \path{normalOn_smul}, \path{degree_normalOn_le}, \path{normalOn_mono_of_retained}, \path{normalOn_congr}, \path{normalOn_zero}, in \path{B0014/NormalForm.lean}, \path{B0014/Reduction.lean}
\item[\cref{lem:rkcount}] \path{restrictRank_eq}, \path{mulLeft_eq_comp}, \path{extendByZero_injective}, in \path{B0014/Downset.lean}
\item[\cref{lem:ratio}] \path{restrictRank_ratio_antitone}, \path{downset_ratio_antitone}, \path{local_lym}, \path{weighted_ratio_antitone}, in \path{B0014/Downset.lean}
\item[\cref{lem:half}] \path{half_rank}, in \path{B0014/Approx.lean}
\item[\cref{lem:halfcount}] \path{card_half}, in \path{B0014/Approx.lean}
\item[\cref{lem:oneround}] \path{one_round}, in \path{B0014/Approx.lean}
\item[\cref{lem:iterate}] \path{product_approx_aux}, in \path{B0014/Approx.lean}
\item[\cref{lem:binom}] \path{binomSum_le_nat}, \path{choose_sub_ratio}, in \path{B0014/Approx.lean}
\item[\cref{prop:approx}] \path{product_approx}, in \path{B0014/Approx.lean}
\item[\cref{lem:support}] \path{persists}, \path{union_closed}, \path{absorb}, \path{fresh_leaf}, \path{mem_boundary_iff}, \path{boundary_subset_iff}, in \path{B0014/Support.lean}, \path{B0014/Reduction.lean}
\item[\cref{lem:closure}] \path{boundaryClosure_spec}, \path{card_mul_two_le}, \path{subset_boundaryClosure}, \path{boundaryClosure_subset}, in \path{B0014/Reduction.lean}
\item[\cref{lem:leaf}] \path{exists_leaf_substitution}, in \path{B0014/Reduction.lean}
\item[\cref{lem:nfsupport}] \path{support_normalOn_mono}, \path{normalOn_notMem}, \path{anfCoeff_update}, in \path{B0014/Reduction.lean}
\item[\cref{lem:substret}] \path{retainedOn_of_subst}, \path{mono_subst}, in \path{B0014/Reduction.lean}
\item[\cref{lem:local}] \path{normalOn_local}, in \path{B0014/Reduction.lean}
\item[\cref{def:reduction}] \path{reduce}, in \path{B0014/Defs.lean}
\item[\cref{lem:redid}] \path{lem_redid}, \path{boundaryClosure_eq_empty}, in \path{P0004/Theorems.lean}, \path{B0014/Reduction.lean}
\item[\cref{lem:redbasic}] \path{lem_redbasic}, in \path{P0004/Theorems.lean}
\item[\cref{lem:redaxiom}] \path{reduce_axiom}, in \path{B0014/Reduction.lean}
\item[\cref{lem:redmul}] \path{reduce_mono_mul_reduce}, \path{reduce_mono_mul_reduce_of_degree}, in \path{B0014/Reduction.lean}
\item[\cref{lem:redideal}] \path{reduce_mono_mul_eq_zero}, \path{reduce_mul_zero}, in \path{B0014/Reduction.lean}
\item[\cref{lem:cover}] \path{reduce_of_cover}, in \path{B0014/Finite.lean}
\item[\cref{lem:mask}] \path{mask_refutes}, in \path{B0014/Finite.lean}
\item[\cref{lem:delstep}] \path{LayerDeletion.zero}, \path{LayerDeletion.step}, \path{LayerDeletion.step_real}, in \path{B0014/Deletion.lean}
\item[\cref{lem:dellevel}] \path{LayerDeletion.one_level}, \path{LayerDeletion.back}, in \path{B0014/Deletion.lean}
\item[\cref{lem:deletion}] \path{LayerDeletion.backward}, \path{LayerDeletion.layers}, \path{LayerDeletion.charge}, \path{LayerDeletion.exp_loss}, \path{LayerDeletion.weighted}, in \path{B0014/Deletion.lean}
\item[\cref{lem:rank}] \path{lem_rank}, \path{count_le_rank}, \path{boundaryFamily_card_pos}, \path{LayerDeletion.weighted}, in \path{P0004/Theorems.lean}, \path{B0014/Reduction.lean}, \path{B0014/Finite.lean}, \path{B0014/Deletion.lean}
\item[\cref{lem:budget}] \path{lem_budget}, in \path{P0004/Theorems.lean}
\item[\cref{prop:finite}] \path{finite_inequality}, \path{boundaryFamily_card_pos}, \path{degree_axioms_le}, \path{degree_sum_le}, in \path{B0014/Finite.lean}
\item[\cref{lem:whpfacts}] \path{WithHighProb.mono}, \path{WithHighProb.and}, \path{withHighProb_of_bad}, \path{withHighProb_of_eps}, in \path{B0014/Counting.lean}, \path{B0014/Boundaries.lean}
\item[\cref{lem:probfacts}] \path{card_pi_indep}, \path{card_scope_meets}, \path{choose_div_choose_le}, \path{card_filter_and_update_le}, in \path{B0014/Counting.lean}, \path{B0014/Trees.lean}
\item[\cref{lem:expansion}] \path{lem_expansion}, \path{chiConst}, \path{gammaConst}, \path{bad_count_le}, in \path{P0004/Constants.lean}, \path{B0014/Expansion.lean}
\item[\cref{def:counts}] \path{connectedCount}, \path{pairCount}, in \path{B0014/Defs.lean}, \path{B0014/Boundaries.lean}
\item[\cref{lem:trees}] \path{card_connected_le}, \path{exists_tree}, \path{layer_covers}, \path{card_tree_le}, \path{choose_tree_le}, \path{sum_connectedCount_le}, in \path{B0014/Trees.lean}
\item[\cref{lem:Xwhp}] \path{connectedCount_whp}, \path{card_bad_le}, \path{card_large_markov}, \path{card_large_cheb}, \path{variance_le}, \path{sq_connectedCount_le}, \path{card_mul_sum_disjoint_le}, \path{connected_union}, \path{connectedCount_pos}, \path{markov_count}, \path{chebyshev_count}, in \path{B0014/Boundaries.lean}, \path{B0014/Counting.lean}
\item[\cref{lem:Ywhp}] \path{pairCount_whp}, \path{sum_pairCount_le}, \path{card_scopes_overlap}, \path{card_overlap_mul_le}, \path{card_superset_eq}, \path{card_boundary_pair}, in \path{B0014/Boundaries.lean}
\item[\cref{lem:weight}] \path{weight_le}, \path{geom_term_le}, \path{boundary_exponent}, \path{card_boundary_singleton}, \path{expanding_nat}, in \path{B0014/Boundaries.lean}
\item[\cref{prop:random}] \path{prop_random}, \path{zetaConst}, \path{q0Const}, \path{nuConst}, \path{weight_le}, \path{connectedCount_whp}, \path{pairCount_whp}, in \path{P0004/Constants.lean}, \path{B0014/Boundaries.lean}
\item[\cref{lem:cube}] \path{sq_le_of_cube_le}, in \path{B0014/Main.lean}
\item[\cref{lem:monotone}] \path{BinaryScalarRefutation.toShared}, \path{refutes_mono}, \path{scalarSpan_coefficientSpan}, in \path{B0014/Monotone.lean}
\item[\cref{prop:constants}] \path{prop_constants}, in \path{P0004/Constants.lean}
\item[\cref{prop:arity}] \path{productCount_pos_of_refutes}, \path{prop_arity}, in \path{P0004/Theorems.lean}
\item[\cref{prop:complete}] \path{LinearFactorsComplete}, \path{LinearFactorsComplete_holds}, \path{linearFactorsComplete}, \path{refutes_points}, \path{refutes_chain}, \path{pointInd}, \path{isProduct_pointInd}, \path{scalarSpan_pointInd}, \path{prop_complete}, in \path{B0014/Statements/Main.lean}, \path{B0014/Verify.lean}, \path{B0014/Completeness.lean}, \path{P0004/Theorems.lean}
\end{itemize}
\end{small}

\end{document}